\documentclass{article}
\usepackage[T1]{fontenc}
\usepackage{microtype,graphicx,booktabs,tikz}
\usepackage[hyperfootnotes=false]{hyperref}

\usepackage[letterpaper,textwidth=6.98in,textheight=9in]{geometry}
\usepackage{times,natbib}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathcal N}
\newcommand{\G}{\mathcal G}
\newcommand{\HH}{\mathcal H}
\newcommand{\TT}{\mathcal T}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}

\newcommand{\TV}{\mathrm{TV}}
\newcommand{\KL}{\mathrm{KL}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\He}{\mathrm{He}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\var}{\operatorname{Var}}
\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\bkt}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\ind}{\mathbf 1}
\newcommand{\mset}[1]{\{\!\{#1\}\!\}}
\newcommand{\net}[1]{\widehat{#1}}

\begin{document}
\hypersetup{pdftitle={The Cost of Shuffling One Bit per Increment in a Gaussian Time Series},pdfauthor={Zhonghan Wang}}
\twocolumn[\begin{center}
{\Large\bfseries The Cost of Shuffling One Bit per Increment in a Gaussian Time Series\par}\medskip
\href{https://orcid.org/0009-0005-0318-3804}{Zhonghan Wang}\\
Independent Researcher\quad 28 December 2026
\end{center}\bigskip]

\hypersetup{pdfauthor={Zhonghan Wang},pdfsubject={Preprint}}

\begin{abstract}
Suppose we keep every signed increment of an encoded time series, discard time order, and record one randomized bit about the sum of each adjacent pair. Does it matter which bit came with which increment? For a stationary bivariate Gaussian autoregression with a fixed whitened encoder, we test linear recoverability against readout error at least $\eps$ and no increase in coordinatewise prediction loss. Keeping the matches takes $\Theta(\eps^{-1})$ frames, while keeping only the bit count takes $\Theta(\eps^{-2})$ or $\Theta(\eps^{-1})$ according to an explicit spectral criterion. The lower bound controls the joint law of the entire unordered increment sample, its labeled endpoints, and any histogram of the sums with a bounded number of categories, even if the bins vary with sample size. The faster rate returns if the marginal is exactly Gaussian or if the logger uses the increment to decide which successes to count. On synthetic paths the finite-sample power of a rate-optimal test can still be very low.
\end{abstract}

\section{Introduction}

A predictor can score well by replacing a fast coordinate with a nonlinear feature of a slower one. For example, if two independent Gaussian coordinates have lag-one correlations $r$ and $s<r^2$, the centered square of the slow coordinate has correlation $r^2$. Substituting this feature for the fast coordinate improves prediction and loses the fast coordinate entirely. This leaves an audit problem. Given a fixed encoder that predicts well, can a small part of its output reveal a failure of linear recovery?

Consider a logger that, at each step, keeps the signed change and a bit computed from the sum of the two outputs. It can store the bit next to its change or aggregate all bits in a counter. Both designs use the same path, the same changes and exactly the same random bits. Neither retains timestamps. In one case a single empirical covariance can detect local departures from linearity. In the other case even unlimited computation on the remaining data can cost a factor of order $1/\eps$ in sample size.

The role of time dependence is subtle. In the independent-row version of the problem, results on broken samples control the effect of losing the matches \citep{jiao}. Here the changes telescope to the difference of the two endpoints. Under the null, their sum stays tight while the sum of independent copies spreads on the $\sqrt{m}$ scale. The two unordered experiments have total variation distance tending to one. In fact, with slightly more information per sum, shared endpoints can \emph{restore} the missing matches.

We prove a sharp classification for one chain with all adjacent pairs retained. The main difficulty is the lower bound. A perturbation can be invisible to first order in each one-edge marginal and still leave information in the dependencies across the whole sample. We use segment reversals preserving the unordered changes, a likelihood recursion on intervals, and a conditional smoothing argument for the count. The upper bounds use the geometry of prediction loss to handle measurable encoders, including noninvertible ones with no fourth moment.

\paragraph{Context.}
Work on joint-embedding predictive architectures studies when a population objective identifies latent coordinates. In the equal-correlation Gaussian setting, \citet{klindt} control recovery using alignment and whitening errors. In the unequal-correlation setting, \citet[Theorem 2]{wang} study joint Gaussian matching under information preservation. \citet[Theorem 11]{marchesi} uses a two-step closure condition and a Gaussian marginal. Our receiver has no two-step labels. We assume neither joint Gaussianity nor an inverse for the encoder. We take prediction quality as a promise and ask how much data it takes to audit a fixed representation. This makes no claim about learning dynamics.

The Hermite blocks in \citet{wang} give the quadratic form behind our spectral criterion. The additional restriction comes from the directions that the sum and difference statistics fail to detect. Its sign, including equality at zero, determines the sample complexity of the count.

\section{A single path and two ways to keep a bit}
\label{sec:model}
Fix $0<s<r^2<r<1$, put $\rho=(r,s)$ and $\Lambda=\diag(\rho)$. Generate $T=m+1$ frames by
\[
 Z_{i+1}=\Lambda Z_i+(I-\Lambda^2)^{1/2}\xi_{i+1},
 \qquad Y_i=h(Z_i),
\]
where $Z_0,\xi_1,\ldots,\xi_m$ are independent standard Gaussian vectors in $\R^2$. The same measurable $h$ is used at all times, with $\E Y_i=0$ and $\E Y_iY_i^\top=I$. Write $M=\E Y_0 Z_0^\top$ and $K=\E Y_0Y_1^\top$. Our two risks are
\begin{align*}
 \delta&=\inf_W\E\norm{Z_0-WY_0}^2=2-\norm M_F^2,\\
 L&=\inf_{D\ {\rm diagonal}}\E\norm{Y_1-DY_0}^2
 =2-\textstyle\sum_j K_{jj}^2 .
\end{align*}
Set $L_0=2-r^2-s^2$. The hypotheses are
\begin{align}
 H_0&:\ h(z)=Qz\ \text{a.e. for some } Q\in O(2),\notag\\
 H_1&:\ \delta\ge\eps,\quad L\le L_0 . \label{eq:hyp}
\end{align}
The null includes every rotation, even those increasing $L$. Only the alternative has a prediction constraint.

\paragraph{Observation.}
For every $0\le i<m$ form $D_i=Y_i-Y_{i+1}$ and $S_i=Y_i+Y_{i+1}$ on site. Independently draw a vector $v$ uniformly on the unit ball and $a$ uniformly on $[-1,1]$. Reuse this public probe throughout the path. With $f_z(x)=\exp(-(x-z)^2/2)$, draw conditionally independent bits
\[
 A_i\mid Y_{0:m},v,a\ \sim\ \mathrm{Bernoulli}(f_a(v^\top S_i)).
\]
The receiver knows $(v,a)$ and gets either
\begin{align*}
 \cA&=\mset{(D_i,A_i)}_{i=0}^{m-1},\\
 \cB&=\big(\mset{D_i}_{i=0}^{m-1},\,\textstyle\sum_i A_i\big).
\end{align*}
Double braces denote a multiset. A separate uniform shuffle of the bits is equivalent to the count, since given the count one can simulate that shuffle. Both receivers get all exact signed changes. Neither gets times, $Z$, $h$, $Q$, $K$, $L$, or any other summary. We also compare with the entire ordered sequence of output pairs, equivalently $Y_{0:m}$.

\paragraph{Quantifiers.}
Fix $0<\alpha,\beta$ with $\alpha+\beta<1$. For an observation $\mathcal E$, let $N_{\mathcal E}(\eps)$ be the smallest $T$ admitting a test with worst-case size at most $\alpha$ and worst-case miss probability at most $\beta$. The spectrum is known unless stated otherwise. Encoders may depend on $\eps$, $T$ and the test design, but are fixed before any probes, path or random coins are drawn. Errors average over all these draws. Constants below may depend on the fixed spectrum and error targets.

Set $c_+=(1+s)/(1+r)$ and define
\begin{equation}
 \HH_j(c)=r^2-r^j s+j c^2s(s-r^j).
 \label{eq:HH}
\end{equation}
Call a spectrum \emph{hard} if some even $j\ge2$ has $\HH_j(c_+)\le0$. This is a finite check since $r^j\le s$ gives strict positivity. For example, $(.99,.8)$ is hard already at $j=2$, with $\HH_2(c_+)\simeq-0.03974$.

\begin{theorem}[Cost of losing the pairing]\label{thm:main}
As $\eps\downarrow0$, the full path and $\cA$ both require $\Theta(\eps^{-1})$ frames. The paired test can be chosen without knowing $r,s$. For the count,
\[
 N_{\cB}(\eps)=
 \begin{cases}
 \Theta(\eps^{-2}) &\text{on hard spectra},\\
 \Theta(\eps^{-1}) &\text{otherwise}.
 \end{cases}
\]
For each fixed integer $J$, the quadratic lower bound holds uniformly over all histograms of the sums with at most $J$ categories, even with both endpoints labeled. The marking kernel may depend on $T$, $\eps$ and an independent public probe. Conditional on these, every edge uses the same kernel of its sum, with independent private coins. The hard encoders can be smooth diffeomorphisms with $L=L_0$, $\eps\le\delta\le2\eps$ and $\norm{Dh-I}_\infty\to0$.
\end{theorem}

\begin{figure}[t]
\centering
\input{figures/frontier}
\begin{tikzpicture}[x=.82\columnwidth,y=3.35cm,font=\footnotesize]
 \definecolor{deepteal}{RGB}{0,97,104}
 \definecolor{orange}{RGB}{172,70,6}
 \fill[deepteal!12] (0,1) -- plot coordinates {\frontiercurve} -- cycle;
 \fill[black!10] (.9025,0) -- (1,0) -- (1,1) -- plot[domain=1:0,samples=45] ({(.95+.05*\x)^2},\x) -- cycle;
 \foreach \u/\l in {0/.95,.2/.96,.4/.97,.6/.98,.8/.99,1/1}{
   \draw[black!19,very thin] (0,\u)--(1,\u);
   \node[anchor=east] at (0,\u) {\l};
 }
 \foreach \u/\l in {0/0,.2/.2,.4/.4,.6/.6,.8/.8,1/1}{
   \draw[black!19,very thin] (\u,0)--(\u,1);
   \node[anchor=north] at (\u,0) {\l};
 }
 \draw[black!70,thin] (0,1)--(0,0)--(1,0);
 \draw[deepteal,line width=1.25pt] plot coordinates {\frontiercurve};
 \draw[orange,dash pattern=on 3pt off 1.7pt,line width=.85pt] plot coordinates {\secondcurve};
 \draw[black!72,dash pattern=on .8pt off 1.25pt,line width=.85pt] plot coordinates {\fourthcurve};
 \fill[black] (.8,.8) circle (1.8pt);
 \draw[black!70,thin] (.794,.81)--(.74,.90)--(.67,.90);
 \node[anchor=east] at (.68,.90) {$\scriptstyle (.99,.8)$};
 \node[anchor=west,deepteal] at (.257,.720) {$\Theta(\varepsilon^{-2})$};
 \node[anchor=west] at (.035,.24) {$\Theta(\varepsilon^{-1})$};
 \node[rotate=90] at (-.155,.50) {Slow correlation $r$};
 \node at (.5,-.23) {Fast correlation $s$};
 \draw[deepteal,line width=1.25pt] (.005,-.405)--(.095,-.405);
 \node[anchor=west] at (.097,-.405) {All even};
 \draw[orange,dash pattern=on 3pt off 1.7pt,line width=.85pt] (.40,-.405)--(.49,-.405);
 \node[anchor=west] at (.492,-.405) {$j=2$};
 \draw[black!72,dash pattern=on .8pt off 1.25pt,line width=.85pt] (.735,-.405)--(.825,-.405);
 \node[anchor=west] at (.827,-.405) {$j=4$};
\end{tikzpicture}
\caption{Frame complexity of the count under whitening. The shaded upper region includes its lower boundary. Individual even degrees can miss much of this region. The dot marks the experimental spectrum $(r,s)$. Gray lies outside $s<r^2$.}
\label{fig:phase}
\end{figure}

The constant may depend on $J$. The matching upper bound uses the specified bit, so on a hard spectrum it also gives the optimal rate over all such rules for $J\ge2$. The extra labels specify the two endpoint values, without their incident change indices. Allowing the logger to compute a joint statistic before erasing the matches also changes the experiment.

\begin{theorem}[Gaussian marginal]\label{thm:strict}
If $Y_0\sim\N(0,I)$ is promised under the alternative, $\cB$ takes $O(\eps^{-1})$ frames. If $\HH_j(1)<0$ for some even $j$, the full path, $\cA$ and $\cB$ all require $\Theta(\eps^{-1})$ frames in this class. This includes every hard spectrum.
\end{theorem}

Here Gaussianity concerns a single full vector. It does not assert Gaussianity of two frames together. Since $r^j>s$ on any witnessing block and $c_+<1$, $\HH_j(1)<\HH_j(c_+)\le0$. The upper bounds for $\cA$, for $\cB$ at the quadratic rate and for Gaussian marginals at the linear rate extend to any fixed dimension, including repeated correlations (Appendix~\ref{app:dim}). The spectral classification is bivariate. Higher degrees can determine the rate.

\begin{corollary}[Shape of the hard set]\label{cor:curve}
For each $s\in(0,1)$, hardness is equivalent to $r\ge R(s)$ for a continuous boundary $\sqrt s<R(s)<1$. It satisfies
\[
 1-R(s)\sim
 \begin{cases}
 s/(4e)& s\to0,\\
 (1-s)/4& s\to1.
 \end{cases}
\]
At the boundary any witnessing degree satisfies $js\to4e$ as $s\to0$.
\end{corollary}

At $(.99,.2)$ both degrees two and four have positive cost, while degree 60 has negative cost. The minimizing even degree can be found by a binary search on first differences (Appendix~\ref{app:curve}). Figure~\ref{fig:phase} shows the boundary.

\section{What the bit detects}\label{sec:upper}

\subsection{The paired rule}

Draw $(w,z)$ independently with the same law as $(v,a)$. Put $C_i=f_z(w^\top D_i)$ and $C_i^0=f_0(w^\top D_i)$. Bars denote averages over all $m$ edges. Compute
\begin{align}
 \net Q&=\overline{AC}-\bar A\bar C,\notag\\
 \net R&=\bar C-\bar C^0\exp\big(-z^2(\bar C^0)^2/2\big).
 \label{eq:stats}
\end{align}
Reject when $\max(|\net Q|,|\net R|)>\sqrt{24/(\alpha m)}$. The first statistic measures dependence of the sum and the change. Given the probe, its population target equals a covariance of two Gaussian kernel evaluations. This type of dependence witness is familiar from analytic kernel tests \citep{fsic}. Testing normality by independence of sums and differences also has a direct precedent for independent inputs \citep{dan}. Here the two inputs of a pair are correlated, adjacent pairs overlap and only one randomized bit of the sum is available.

The second statistic fits a centered Gaussian to a projected change. Indeed, for $X\sim\N(0,q)$,
\[
 G(q,z)=\E f_z(X)=(1+q)^{-1/2}e^{-z^2/(2(1+q))}.
\]
Under the null the sum and the change are independent on each edge. Both population discrepancies vanish.

Why can the threshold ignore the mixing time? Under the null, for any edge statistic $F_i$ with $\E[F_i\mid S_i]=0$ and $\E F_i^2\le1$, we prove $\var(\bar F)\le3/m$. In the Hermite expansion the projection of $F_i$ onto either endpoint loses a factor compensating for the long correlation time of that term. Apply the bound to $A_i(C_i-\E C_i)$ and both centered kernels. Each statistic in \eqref{eq:stats} then has second moment at most $12/m$ (Appendix~\ref{app:tests}). The resulting power guarantee is for each fixed spectrum. Its constants need not be uniform as $r$ tends to one.

Four running sums suffice if both probes are available on site. Rounding each summand down to the $1/m$ grid gives four integer totals at most $m^2$. Increasing the threshold by $3/m$ preserves size and rate. This $O(\log T)$ storage claim excludes the shared probes and the cost of evaluating the measurements. In particular, forming the fourth sum uses the pairing.

\subsection{How prediction limits undetectable directions}

Let $\TT$ be the Gaussian transition operator. Its eigenvalues on the normalized Hermite basis are $\rho^\mu=\prod_i\rho_i^{\mu_i}$. It is positive and compact. The proof treats alternatives far from the null and local alternatives separately.

\paragraph{Far from linear recovery.}
If $\delta$ stays bounded below, every sequence of alternatives has a subsequence along which the population version of $\net R$ tends to a nonzero limit for almost every probe. The subtlety is that whitening need not survive a weak limit. We retain the joint law of $(Z,h(Z))$ and allow a randomized limiting kernel. Lagged covariances still converge by compactness of $\TT$. If the limiting difference were Gaussian, a conditional Gaussian decomposition and log-convexity would force $K=M\Lambda M^\top$ in the limit. This contradicts
\begin{equation}
 s^2\delta\le L-L_0+2r\tr(K-M\Lambda M^\top).
 \label{eq:loss}
\end{equation}
Appendix~\ref{app:rigid} proves this implication using the localization argument of \citet{zheng}.

\paragraph{Local alternatives.}
Write $t=\sqrt\delta\to0$. After a rotation used only in the proof,
\begin{equation}
 Y=(I-t^2\E u_tu_t^\top)^{1/2}Z+t u_t(Z),
 \label{eq:polar}
\end{equation}
where $u_t$ is orthogonal to constants and linear functions and $\norm{u_t}_2=1$. Extract a weak $L^2$ limit $u$. The prediction constraint implies
\begin{align}
 \QQ(u)+s^2(1-\norm u_2^2)&\le0,\label{eq:quad}\\
 \QQ(u)&=\sum_{i,\mu}\rho_i(\rho_i-\rho^\mu)u_{i,\mu}^2 ,\notag
\end{align}
with normalized Hermite coefficients $u_{i,\mu}$. In particular $u\ne0$. Rotation is legitimate here because we first relax the coordinatewise promise to $\norm K_F^2\ge r^2+s^2$. The latter and the probe laws are rotation invariant.

For a fixed probe, each population kernel statistic admits a first-order expansion along $u$. Bounded second derivatives suffice for the remainder. The first variation is real analytic in the probe. As $m\eps\to\infty$, sampling noise is $o_{\PP}(t)$. Thus persistent misses would force the first variation to vanish identically.

To see what this means for $\net Q$, group the coefficients of degree $\ell$ into $P_{\ell,i}(x)=\sum_{|\mu|=\ell}u_{i,\mu}x^\mu/\sqrt{\mu!}$. Fourier transformation in the two kernel locations removes their Gaussian factors. For sum and change frequencies $x,y$, write $X=(I+\Lambda)x$ and $U=(I-\Lambda)y$. The mixed terms of
\begin{equation}
 (x+y)^\top P_\ell(X+U)+(x-y)^\top P_\ell(X-U)
 \label{eq:mixed}
\end{equation}
must vanish. Just the terms quadratic in $U$ force $P_\ell=0$ for every $\ell\ge2$ (Appendix~\ref{app:der}). This contradicts \eqref{eq:quad} and proves the paired upper bound.

\subsection{What remains after aggregation}

For $\cB$ keep $\net R$ and compare the bit average to its Gaussian prediction
\[
 \net U=\bar A-G(v^\top\widehat V_S v,a),\qquad
 \widehat V_S=\Pi_{[0,4]}(4I-\overline{DD^\top}).
\]
Here $\Pi$ clips eigenvalues. Whitening gives $\cov(S)=4I-\cov(D)$. Locally $\widehat V_S$ is accurate to $o_{\PP}(t)$ when $m\eps\to\infty$, even with only second moments. The Gaussian part of the cross term can be truncated while the pure residual costs $O_{\PP}(t^2)$.

A first-order miss now gives two polynomial identities,
\begin{align}
 x^\top(I+\Lambda)^{-1}P_\ell(x)&=0 &&(\ell\ge2),\notag\\
 x^\top(I-\Lambda)^{-1}P_\ell(x)&=0 &&(\ell\text{ odd}).
 \label{eq:blind}
\end{align}
Together they eliminate every odd degree. The second identity alone does not suffice. For instance, the field $(\He_2(x)y,-\frac{1-s}{1-r}\He_3(x))$ gives no first-order change in the difference law. With a Gaussian marginal we also have $x^\top P_\ell(x)=0$ at \emph{all} degrees, which with the first identity eliminates every remaining direction.

Without the marginal promise the even degrees are decisive. The first identity groups the remaining polynomials into Hermite directions indexed by $p,q\ge0$ with $p+q=\ell-1$,
\[
 (\He_p(x)\He_{q+1}(y),-c_+\He_{p+1}(x)\He_q(y)).
\]
These are orthogonal blocks for $\QQ$. The cost is positive if $q\ge1$, and is $(\ell-1)!\HH_\ell(c_+)$ if $q=0$. This is the weighted variation in \citet[Appendix B]{wang}, evaluated on the subspace consistent with \eqref{eq:blind}. Strict positivity on all even blocks contradicts \eqref{eq:quad}. Hence two marginal fits suffice on every spectrum outside the hard set.

On the hard set add a one-sided test for an increase of $\tr K$ using a truncated mean of $\norm{D_i}^2$. The prediction constraint implies that a miss at resolution $o(t^2)$ forces the top eigenvalue of $K$ to be $r-o(t^2)$. The gap between $r$ and all nonlinear Hermite eigenvalues then kills $u_1$. The sum constraint kills $u_2$. This requires $m\eps^2\to\infty$. Appendix~\ref{app:tests} gives thresholds and the uniform risk argument. The complete-path lower bound of order $\eps^{-1}$ uses a small admixture of the centered square. In the Gaussian class we instead use a measure-preserving flow (Appendix~\ref{app:field}).

\subsection{A population consequence}
For a fixed probe let $Q,R$ be the population versions of \eqref{eq:stats}. Write $D_{\cA}=\E_{\rm probe}(Q^2+R^2)$. Also let $J_{\rm pair}$ measure the mean squared characteristic-function discrepancy of a full output pair from a Gaussian with its \emph{actual} covariance, at a uniform direction times an independent standard normal. For either $D=D_{\cA}$ or $D=J_{\rm pair}$, we obtain
\begin{equation}
 D\le C_\rho\delta,\qquad
 \delta\le C_\rho\big[D+(L-L_0)_+\big].
 \label{eq:population}
\end{equation}
Thus exact whitening, vanishing joint discrepancy and $\limsup L\le L_0$ force linear recovery even for a noninvertible encoder. The paired kernel measurements retain this conclusion. Appendix~\ref{app:pop} proves the bounds. Averaging over the probes in this population statement differs from the single random draw used by the test.

\subsection{A counter with access to both inputs}
\label{sec:joint}

Does the receiver actually need to store the matches? Suppose the logger can use the change when generating a mark. Given $A_i=1$, keep this success with probability $C_i$, using fresh independent coins on different edges. Otherwise record zero. Call the resulting bit $B_i$. Send only $\sum_i B_i$ and the same unordered increments, with both probes public. Even the original bit count is discarded.

\begin{proposition}[One joint count]\label{prop:joint}
This modified observation requires $\Theta(\eps^{-1})$ frames on every spectrum of Section~\ref{sec:model}. The test needs neither spectrum nor axes. The two-fit rule for the original count can also dispense with the spectrum when all even costs are positive or the marginal is Gaussian. These guarantees are pointwise in the spectrum.
\end{proposition}

For the joint count, use $\net R$ and
\[
 \widehat U_\times=\bar B-G(v^\top\widehat V_S v,a)\bar C .
\]
The conditional success probability is the product of the two kernels. A vanishing first variation of this residual, evaluated at $w=0$, first forces the sum variation to vanish. The remaining variation at arbitrary $w$ is exactly the covariance variation used for the paired rule. To choose a level threshold without the spectrum, a one-sided estimate from the smallest sample eigenvalue of the changes suffices (Appendix~\ref{app:joint}). The quadratic count rule still uses $r+s$.

Public random projections and joint indicators are also used for independence testing of discrete data under local privacy \citep[full version, Algorithm 8]{acharya}. Here the exact changes supply the marginal information needed to interpret a single joint count. There is no privacy guarantee.

Both counters have $m+1$ possible values. What changes is the use of the match at acquisition. The lower bound in Theorem~\ref{thm:main} applies to the original sum-only kernel and allows arbitrary redesigns within that class. The modified bit depends on both inputs. The synthetic comparisons below use the original bits throughout.

\section{Why a histogram can cost quadratically many frames}\label{sec:low}

Let $\G_m$ consist of $Y_0,Y_m$ in that order and the multiset of all $m$ signed increments. Fix $J<\infty$. For a Markov kernel $B$ from sums to $J$ symbols, let $C_B$ be its count vector. The lower bound will follow from
\begin{equation}
 \sup_B \TV\big(\mathcal L_h(\G_m,C_B),
                 \mathcal L_{\id}(\G_m,C_B)\big)\to0
 \label{eq:tv}
\end{equation}
whenever $m\eps^2\to0$, with the \emph{same} admissible $h=h_\eps$ for all the kernels. We give a proof overview here. Appendices~\ref{app:field}--\ref{app:pois} provide the full argument.

\subsection{A perturbation invisible to both margins}

Choose a witnessing even $j$ and write
\[
 w_{j,c}(x,y)=(\He_{j-1}(x)y,-c\He_j(x)).
\]
At $c=c_+$ the first variation of the sum law vanishes by \eqref{eq:blind}. Evenness makes the first variation of the increment law vanish too. The quadratic cost of the field is $(j-1)!\HH_j(c_+)\le0$. Add a multiple of a higher even block of positive cost so that the combined cost is zero. At equality this multiple is simply zero.

For an amplitude $t\asymp\sqrt\eps$, truncate the field smoothly at radius proportional to $\sqrt{\log(1/t)}$. The small family $|c-c_+|\le t$ lets us set $L=L_0$ after exact centering and whitening. Indeed $\HH_j'(c_+)<0$, so the variation in $L$ at the two ends of this interval is of order $t^3$ with opposite signs, dominating the $O(t^4)$ remainder. The density of one sum relative to the null differs from one by $O(t^2)$ in $L^2$, uniformly in this construction. The cost in full-path total variation of removing the final centering and whitening is $O(t^2\sqrt{m+1})$. For the proof we can therefore work with an auxiliary map
\[
                  g_t(y)=y+t V(y),\qquad V(-y)=V(y).
\]
We choose $V$ at the final $t$ and freeze it when taking derivatives in a separate parameter.

\paragraph{Where the independent-row proof breaks.}
For independent copies of an adjacent pair, the two marginal density bounds would give squared Hellinger error $O(mt^4)$ relative to independent null margins. The remaining effect of shuffling is controlled by the permutation likelihood formula of \citet[Theorem 1]{jiao} for fixed positive category probabilities (Appendix~\ref{app:iid}). Related tests study correlated databases and hidden linear dependencies \citep{elimelech,gong}. For our path the input rows to such a calculation share endpoints. Even after shuffling, $\sum_i D_i=Y_0-Y_m$. This identity rules out a total variation approximation by independent rows. Estimation from unlinked dependent data \citep{burman} also differs from testing against a perturbation of this entire unordered sample.

\subsection{Controlling all the increments at once}
\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.1\columnwidth,y=.49cm,font=\footnotesize]
 \definecolor{prior}{RGB}{0,97,104}
 \definecolor{target}{RGB}{172,70,6}
 \definecolor{later}{RGB}{67,72,92}
 \foreach \x/\j in {0/0,1/1,2/2,3/3,4/4,5/5,6/6,7/7,8/8}{
   \ifnum\j<4\def\cc{prior}\else\ifnum\j=4\def\cc{target}\else\def\cc{later}\fi\fi
   \fill[\cc!12] (\x+.035,1.11) rectangle (\x+.965,1.99);
   \node[text=\cc] at (\x+.5,1.55) {$D_{\j}$};
 }
 \foreach \x/\j in {0/0,1/6,2/5,3/4,4/3,5/2,6/1,7/7,8/8}{
   \ifnum\j<4\def\cc{prior}\else\ifnum\j=4\def\cc{target}\else\def\cc{later}\fi\fi
   \fill[\cc!12] (\x+.035,-.49) rectangle (\x+.965,.39);
   \node[text=\cc] at (\x+.5,-.05) {$D_{\j}$};
 }
 \draw[prior,thin] (.05,2.18)--(3.95,2.18);
 \draw[later,thin] (5.05,2.18)--(8.95,2.18);
 \node[prior] at (2,2.64) {Prefix};
 \node[target] at (4.5,2.64) {Target};
 \node[later] at (7,2.64) {Suffix};
 \draw[black!65,thin,dashed] (1,2.04)--(1,-.55);
 \draw[black!65,thin,dashed] (7,2.04)--(7,-.55);
 \draw[->,prior,line width=.6pt] (1.5,1.06)--(6.5,.44);
 \draw[->,later,line width=.6pt] (6.5,1.06)--(1.5,.44);
 \draw[->,target,line width=.6pt] (4.5,1.06)--(3.5,.44);
 \node[prior] at (.50,-.97) {P};
 \node[later] at (2,-.97) {Q Q};
 \node[target] at (3.5,-.97) {E};
 \node[prior] at (5.5,-.97) {P P P};
 \node[later] at (8,-.97) {Q Q};
\end{tikzpicture}
\caption{Reversing positions 1 through 6 preserves the increment bag and the two endpoints. Label the original prefix P, target E and suffix Q. Among orders with the same target at position 4 and the same prefix set, the new leading P run and the new position of E reveal both cuts. This makes the reversal images disjoint within each class. Positions start at zero.}
\label{fig:reverse}
\end{figure}

Write $P_t$ for the auxiliary path law and $P_0$ for the identity. The key bound, valid for $t^2\sqrt m$ small, is
\begin{equation}
 \left\|\frac{dP_t|_{\G_m}}{dP_0|_{\G_m}}-1\right\|_{2,0}
 \le C a_m,\qquad a_m=t m^{1/6}+t^2\sqrt m .
 \label{eq:lik}
\end{equation}
It also holds with one cut revealed and a separate bag of changes on each side. In the lower-bound regime both terms vanish. A direct Taylor expansion of the full-path likelihood would already fail when $mt^2$ is large.

\paragraph{First derivative.}
Let $S^f_{a:b}$ denote the sum of the forward transition scores at zero. Detailed balance permits a correction depending only on the two endpoints that makes each summand symmetric in its arguments. The corrected score is odd under simultaneous negation. These two symmetries suggest sending
\[
 Y_i\longmapsto Y_a+Y_b-Y_{a+b-i}\quad (a\le i\le b).
\]
This reverses the order of the changes within the interval and leaves $\G_m$ intact. When $Y_a+Y_b$ is small, the corrected score nearly changes sign.

The challenge is to find enough such reversals while paying for the change of density. Take $a,b$ in two separated windows of size and separation comparable to $n$. Upweight pairs with $\norm{Y_a+Y_b}\le\eta$ by a factor of order $\eta^{-2}$. The root mean square cost of this reweighting is $O(1+n^{-1/2}\eta^{-1})$. A bounded correction for the exact density ratio leaves a term linear in $Y_a+Y_b$ and a remainder of order $n^{3/2}\eta^2(1+1/(n\eta))$. In the squared norm of the average linear term, integrate over one small ball after conditioning on four anchor values. Its constant part cancels by symmetry. At $\eta=n^{-2/3}$ the linear term is bounded and the other two costs are $O(n^{1/6})$. Summing over geometrically growing windows from the two ends yields
\[
 \norm{\E_0[S^f_{0:m}\mid\G_m]}_2\le C m^{1/6}.
\]
No regularity of the receiver's test is used.

\paragraph{Beyond the first derivative.}
With the starting density held fixed, split an interval in half. The projected likelihood minus one is the projection of the sum of the two child deviations and their product. Expand only the linear terms. Products within a level are orthogonal because the right child's deviation has conditional mean zero given its start. Controlling the left child at its \emph{end} requires a different argument. A weighted second-moment bound and reversibility handle the change in the stationary density. Summing the levels gives \eqref{eq:lik} without a logarithmic loss. This step explains why a small projected score at zero alone would be insufficient.

\subsection{The counts and the increments jointly}

First suppose all category probabilities stay positive in the limit. The one-cut version of \eqref{eq:lik} controls the changes in the first two moments of the count \emph{conditional on} $\G_m$. A block expansion then compares its characteristic functions at frequencies $x/\sqrt m$ in variation norm over the increment records. To reach total variation on the lattice we still need large frequencies. On a two-edge interval the middle value $b$ can be replaced by $a+c-b$ with the endpoints $a,c$ held fixed. This leaves the record unchanged and translates both sums by the same amount. We show that a nearly invariant count phase would make a single symbol's phase nearly constant, uniformly over kernels of nonvanishing category probabilities. Conditional on all two-edge records, the blocks are independent. Their characteristic functions multiply, giving Gaussian decay after discarding events of vanishing probability. Fourier inversion now controls the joint law.

\paragraph{Why allowing the bins to change needs more.}
A bin can move into a tail or shrink to a fine collection of intervals. The preceding lattice estimate need not be uniform as a category probability $p$ tends to zero. For such a category, let $N$ count its occurrences in $k$ consecutive edges. For $mp$ bounded below we prove, under either law,
\begin{equation}
 \lim_{k\to\infty}\limsup_{m\to\infty}
 \frac{\E[(\E[N\mid\G_k])^2]}{kp}=0 .
 \label{eq:rare}
\end{equation}
Given $\G_k$, draw two independent orders of the same increments. Different linear forms for the two sums give a negligible joint hit by Gaussian regression. Identical forms require both the same target increment and the same set of preceding increments. Reversals spanning the target give disjoint images of such orders (Figure~\ref{fig:reverse}). In a tail, even an adjacent swap typically increases the density by an exponential factor. This proves \eqref{eq:rare} by bounding the conditional probability of a collision.

Conditional Poisson approximation then removes rare categories in decreasing order of probability. To keep the common counts in the comparison, couple the common and rare counts to conditionally independent copies within $k$-edge blocks. The total displacement of the common counts is $o_{\PP}(\sqrt m)$. Replace one half of the path at a time, using the other half to smooth that displacement. The distinction between two-edge information for smoothing and the coarser $k$-edge information for resampling is essential. For a shrinking ball of sums, insisting on an independent Poisson approximation given all two-edge records would cost at least $(1-e^{-1/4})/2$ in TV, regardless of path length (Appendix~\ref{app:pois}, even $m$). This proves \eqref{eq:tv}, even for moving bins.

\section{Precision can restore the matches}
\label{sec:prec}
Consider separate unordered lists of increments and projected sums. In the language of homomorphic sensing \citep{tsakiris,peng}, the linear measurements here are fixed by a path.

\begin{proposition}[Two separate lists]\label{prop:lists}
Let $e=v/\norm v$ and send the rounded projections $e^\top S_i$ in a separate list. Some choice of $O_{\rho,\alpha}(\log T)$ bits per projection suffices for the $\Theta(\eps^{-1})$ frame rate. Offline recovery and testing take $O(m^2\log m)$ time and $O(m^2)$ words under real comparisons.
\end{proposition}

Since $S_i-S_{i+1}=D_i+D_{i+1}$, ordered differences of projected sums must match a sorted list of pairwise sums of projected changes at least $m-1$ times. Reject on extra matches or overflow. Under the null a false match requires a nonzero Gaussian linear combination with integer coefficients to be small. Uniform nonsingularity of the path covariance allows a polynomial grid. The true matches alone order the sums into a directed path. Consecutive matches share one change, recovering the alignment (Appendix~\ref{app:recover}).

\section{What happens at finite sample sizes?}
\label{sec:exp}
\begin{table}[t]
\caption{Held-out rejection percentages on 3,200 paired paths. All scores use independent null calibration at a 5\% target. The alternative is the prespecified whitened example at 8,193 frames with $\delta=0.0006434$.}
\label{tab:main}
\centering
\begin{tabular}{@{}lrr@{}}
\toprule
Receiver and score & Null & Power\\
\midrule
Paired, four means & 4.31 & 4.53\\
Count, three discrepancies & 5.00 & 5.41\\
\midrule
Changes only, directional & 4.38 & 11.25\\
Count, directional & 4.53 & 11.47\\
Paired, directional & 4.84 & 25.53\\
Paired, deliberately mismatched & 5.97 & 9.13\\
\midrule
Ordered path, directional & 4.50 & 100.00\\
Adjacent pairs, Mardia skewness & 4.88 & 6.84\\
Single frames, Mardia skewness & 5.00 & 5.00\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{The worst result.}
At $(r,s)=(.99,.8)$ the explicit thresholds for $\cA$ and $\cB$ each produced zero rejections in 3,200 trials in every one of twelve alternative cells. Even after null calibration, the four means of \eqref{eq:stats} had only $4.53\%$ power at the primary setting, against $5.41\%$ for the three count-based discrepancies. An analytic bound derived after the experiment places the probability that either original rule rejects below $0.49\%$ on these alternatives at 8,193 frames (Appendix~\ref{app:cap}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.032\columnwidth,y=.52cm,font=\footnotesize]
\definecolor{tealS}{RGB}{0,97,104}
\definecolor{amberS}{RGB}{172,70,6}
\fill[black!4] (-7,3.45) rectangle (20,6.53);
\foreach \x in {0,5,10,15,20}{
 \draw[black!23,thin] (\x,.35)--(\x,6.53);
 \node[anchor=north] at (\x,.35) {\x};
}
\draw[black!75] (0,.35)--(0,6.53);
\draw[black!60,thin] (0,.35)--(20,.35);
\node at (10,-.77) {Power difference (percentage points)};
\node[anchor=west] at (-6.8,5) {\textbf{W}};
\node[anchor=west] at (-6.8,2) {\textbf{G}};
\node[anchor=east] at (-.5,6) {$1/64$};
\draw[amberS,line width=1.1pt] (1.468750,6.150)--(4.437500,6.150);
\draw[amberS,fill=white,line width=.85pt] (2.875000,6.150) circle (1.75pt);
\draw[tealS,line width=1.1pt] (11.812500,5.850)--(16.250000,5.850);
\fill[tealS] (14.062500,5.850) ++(-1.75pt,-1.75pt) rectangle ++(3.5pt,3.5pt);
\node[anchor=east] at (-.5,5) {$1/32$};
\draw[amberS,line width=1.1pt] (7.593750,5.150)--(11.938281,5.150);
\draw[amberS,fill=white,line width=.85pt] (9.781250,5.150) circle (1.75pt);
\draw[tealS,line width=1.1pt] (12.843750,4.850)--(17.250000,4.850);
\fill[tealS] (15.031250,4.850) ++(-1.75pt,-1.75pt) rectangle ++(3.5pt,3.5pt);
\node[anchor=east] at (-.5,4) {$1/16$};
\draw[amberS,line width=1.1pt] (1.375000,4.150)--(4.093750,4.150);
\draw[amberS,fill=white,line width=.85pt] (2.687500,4.150) circle (1.75pt);
\draw[tealS,line width=1.1pt] (0.000000,3.850)--(0.000000,3.850);
\fill[tealS] (0.000000,3.850) ++(-1.75pt,-1.75pt) rectangle ++(3.5pt,3.5pt);
\node[anchor=east] at (-.5,3) {$1/64$};
\draw[amberS,line width=1.1pt] (1.218750,3.150)--(4.000000,3.150);
\draw[amberS,fill=white,line width=.85pt] (2.500000,3.150) circle (1.75pt);
\draw[tealS,line width=1.1pt] (11.687500,2.850)--(15.312500,2.850);
\fill[tealS] (13.593750,2.850) ++(-1.75pt,-1.75pt) rectangle ++(3.5pt,3.5pt);
\node[anchor=east] at (-.5,2) {$1/32$};
\draw[amberS,line width=1.1pt] (7.218750,2.150)--(11.718750,2.150);
\draw[amberS,fill=white,line width=.85pt] (9.468750,2.150) circle (1.75pt);
\draw[tealS,line width=1.1pt] (13.593750,1.850)--(18.094531,1.850);
\fill[tealS] (15.656250,1.850) ++(-1.75pt,-1.75pt) rectangle ++(3.5pt,3.5pt);
\node[anchor=east] at (-.5,1) {$1/16$};
\draw[amberS,line width=1.1pt] (1.625000,1.150)--(4.187500,1.150);
\draw[amberS,fill=white,line width=.85pt] (2.843750,1.150) circle (1.75pt);
\draw[tealS,line width=1.1pt] (-0.093750,0.850)--(0.000000,0.850);
\fill[tealS] (-0.031250,0.850) ++(-1.75pt,-1.75pt) rectangle ++(3.5pt,3.5pt);
\draw[amberS,fill=white,line width=.85pt] (-5.5,7.2) circle (1.75pt);
\node[anchor=west] at (-5,7.2) {2,049 frames};
\fill[tealS] (7.7,7.2) ++(-1.75pt,-1.75pt) rectangle ++(3.5pt,3.5pt);
\node[anchor=west] at (8.2,7.2) {8,193 frames};
\end{tikzpicture}
\caption{Paired minus count power for the directional scores. Rows give the perturbation amplitude for the whitened (W) and Gaussian (G) maps. Bars are paired bootstrap intervals, adjusted to $98\frac13\%$ at the primary setting (W, $1/64$, longer path) and descriptive $95\%$ elsewhere. Power saturates at the largest amplitude on the longer paths.}
\label{fig:power}
\end{figure}

\paragraph{Design.}
We fixed the hypotheses, statistics, random streams, sample sizes and contrasts before generating fresh synthetic paths. There were 32 development paths for implementation checks, 7,999 independent calibration paths and 3,200 test paths. Each test path supplied prefixes of 2,049 and 8,193 frames and shared randomness across methods. We used a whitened quadratic perturbation rotated to $L=L_0$ and a Gaussian-preserving flow at three amplitudes. The perturbation is an illustration of a difficult direction, with no global invertibility guarantee. Appendix~\ref{app:exp} gives the formulas and all cells.

\paragraph{Does the match carry useful information?}
To separate the observation from the particular test, we also specified scores targeting the quadratic direction. Both receivers estimate the axes from the changes and know the spectrum. The paired score adds one standardized covariance between the bit and a quadratic feature of the change. Table~\ref{tab:main} shows a paired power gain of 14.06 percentage points over the directional count score. The approximate $98\frac13\%$ bootstrap interval is $[11.81,16.25]$, resampling calibration and test paths separately with a three-comparison correction. Of the 3,200 paired paths, 572 were rejected only by the paired score and 122 only by the count score. The observed false-positive rates differ by $0.31$ points. An independent permutation of the bits removes the gain. The full-path score rejects on all 3,200 alternative paths at this setting.

\section{Scope}
At the weakest amplitude on the longer Gaussian paths, the gain is 13.59 points even though the minimax exponents agree (Figure~\ref{fig:power}). A finite power gap alone cannot diagnose a change of exponent. The theory concerns a fixed encoder and exact increments. It yields no training or real-video guarantee.

Both loggers must access adjacent outputs together to compute sums. With both probes on site one can accumulate the cross moment, or use Proposition~\ref{prop:joint} to send one integer with the exact changes.

It remains open which growing alphabet sizes permit a faster rate without the matches, and how robust the separation is to errors in the increments. Recovery uses exact additive identities. Common postprocessing of the increments preserves the bounded-histogram lower bound, but could affect the matching upper bound.

\section*{AI Disclosure Statement}
\begin{samepage}
Zhonghan Wang directed the research, set its objectives and verification criteria, and takes responsibility for this work. Generative AI contributed extensively to proof discovery and checking, literature review, experimental design, code, analysis, figures and writing. A second model family reviewed selected anonymized proofs. These checks do not constitute human peer review.\par
\end{samepage}

\section*{Impact Statement}
\begin{samepage}
This work studies how aggregation affects a statistical audit of a representation. Exact changes and separately stored projections may reveal more about temporal order than a data holder intends. Removing timestamps alone should not be relied on for privacy. The evaluations use synthetic Gaussian paths and do not establish reliability for monitoring people or for decisions about individuals.\par
\end{samepage}

\bibliography{references}
\bibliographystyle{plainnat}
\clearpage
\appendix
\onecolumn
\section{From prediction to a signal in the increments}
\label{app:rigid}

\paragraph{Proof map.}
Appendices~\ref{app:rigid}--\ref{app:tests} prove the upper bounds. Appendix~\ref{app:field} proves the lower bounds for the complete path and constructs the alternatives for the histogram lower bound. Appendices~\ref{app:bridge}--\ref{app:lik} control the likelihood after forgetting the order of all changes. Appendices~\ref{app:mom} and \ref{app:lat} add the common counts. Appendices~\ref{app:rare} and \ref{app:pois} handle rare categories and finish \eqref{eq:tv}. These last two appendices are unnecessary when the marking kernel is fixed and independent of the budget. In this case all nonempty categories have positive limiting probabilities after conditioning on a fixed probe, so one can integrate the common-category result over its fixed law. Appendices~\ref{app:recover} and \ref{app:dim} treat the other observation and higher dimensions.

\subsection{Basic inequalities}
We use the probabilists' Hermite polynomials, defined by $\exp(tx-t^2/2)=\sum_{j\ge0}\He_j(x)t^j/j!$. Multi-index products divided by $\sqrt{\mu!}$ give an orthonormal basis under the standard Gaussian density $\varphi$. Conditional expectation of the generating function gives the eigenvalues $\rho^\mu$ of $\TT f(z)=\E[f(Z_1)\mid Z_0=z]$. They are nonnegative, tend to zero with degree, and are bounded by $r$ off the constants. These facts hold for any fixed number of independent coordinates with positive correlations less than one.

Given a public probe, the covariance of two centered functions of disjoint intervals, including their own independent randomization, is bounded in absolute value by the product of their $L^2$ norms times $r^g$, where $g$ is the distance in steps from the last vertex of the earlier interval to the first vertex of the later one. Indeed condition on the two facing vertices and apply the centered operator norm of $\TT^g$. At a shared vertex use Cauchy--Schwarz. For ordered intervals of at least one edge with disjoint interiors this yields
\begin{equation}
 \var\left(\sum_i F_i\right)\le V_\rho\sum_i\var(F_i),\qquad V_\rho=3+2r/(1-r).
 \label{eq:row}
\end{equation}
The bound follows by summing $r^{(j-i-1)_+}$ for $j>i$ and using $2ab\le a^2+b^2$. It applies to single-edge functions and coordinatewise to matrices with the Frobenius norm. It is always applied conditional on any shared probe.

Linear projection gives $MM^\top\preceq I$ and the residual $h(Z)-MZ$ is orthogonal to the linear subspace, which is invariant under $\TT$. Writing $K$ as a matrix of inner products with $\TT$ gives
\[
 0\preceq M\Lambda M^\top\preceq K\preceq rI.
\]
In particular $K$ is symmetric, a consequence of reversibility. By Cauchy--Schwarz on each row,
\[
 \sum_i\left(\sum_j\rho_j M_{ij}^2\right)^2
 \le \sum_{i,j}\rho_j^2 M_{ij}^2
 \le\sum_j\rho_j^2-s^2(2-\norm M_F^2).
\]
The difference of squared diagonal entries costs at most $2r$ times the corresponding diagonal difference. This proves \eqref{eq:loss}. For a spectrum of dimension $d$, replace $2$ by $d$ and $s$ by the minimum correlation.

\subsection{A weak limit may lose variance}

\begin{lemma}\label{lem:far}
Along any sequence satisfying $L\le L_0$ and $\inf\delta>0$, there is a subsequence along which the population version of $\net R$ has a nonzero limit for almost every $(w,z)$.
\end{lemma}
\begin{proof}
The single-frame joint laws of $(Z,h_n(Z))$ are tight by the second moments. Pass to a weak limit $\varphi(x)\dd x\,\kappa_x(\dd y)$ with conditional mean $b(x)$ and output second moment matrix bounded above by $I$. The means still vanish by uniform integrability of first moments. The two-frame limit is obtained by taking a Gaussian input pair and sampling the two outputs independently from $\kappa$ conditional on that pair. To see this, multiply two independent single-frame couplings by the density of the correlated Gaussian inputs relative to independent inputs. Truncate this continuous density at a finite level and then remove the truncation. Its discarded mass is independent of $n$ since the input law is fixed.

Moreover $h_n\rightharpoonup b$ in Gaussian $L^2$. Test first against bounded continuous functions, using uniform integrability, then use density and the uniform norm bound. Consequently $M_n\to M_*=\E[Y Z^\top]$ and $K_n\to K_*=\E[Y Y'^\top]$ in this kernel experiment. The latter uses compactness of $\TT$ on the two conditional means. We have not assumed uniform integrability of squared outputs.

Suppose the limiting difference were Gaussian. Introduce a common standard Gaussian vector $G$ and, conditional on it, take the inputs independently with law $\N(\sqrt\Lambda G,I-\Lambda)$. Apply the kernels independently. For a nonzero-variance output coordinate normalized to have variance one, write $X,X'$ for its two copies. Then $q=1-\E XX'\ge1-r>0$, by applying the centered operator bound to $\E[X\mid Z]$. Thus $(X-X')/\sqrt{2q}$ is standard normal.

We detail the localization step of \citet[Corollary 2.3 and Lemma 3.4]{zheng}. Restrict this last difference to an arbitrary event in $\sigma(G)$, obtaining a subprobability with density bounded by the standard normal density. Its characteristic function is the integral over that event of a squared modulus. It lies between zero and $\exp(-u^2/2)$, the transform of the full measure. The critical Hardy uncertainty theorem \citep[Theorem 22]{tao} implies the subprobability is proportional to the standard Gaussian. The integrable Fourier bound supplies a continuous density version if needed. It follows, using a countable dense set of frequencies, that the conditional difference law is constant almost surely. The normal decomposition theorem of \citet{cramer} applied conditionally shows that $X$ given $G=g$ is Gaussian with variance $q$ and some mean $m(g)$.

It remains to rule out nonlinear conditional means. Let $D_*=I-\Lambda$, $A_*=\sqrt\Lambda D_*^{-1}\sqrt\Lambda$. The density of $\N(\sqrt\Lambda g,D_*)$ relative to $\N(0,I)$ is bounded uniformly in the input variable when $g$ stays in a compact set, since all correlations are positive. Conditional first moments and characteristic functions therefore have continuous versions by dominated convergence. The stated conditional Gaussian law holds for every real $g$ for this kernel version. For every real $b_0$, completing the square gives
\begin{equation}
 e^{g^\top A_*g/2+b_0m(g)+q b_0^2/2}
 =\int e^{g^\top\sqrt\Lambda D_*^{-1}x}
     \E[e^{b_0X}\mid Z=x]\dd\N(0,D_*)(x).
 \label{eq:lap}
\end{equation}
The right side is a Laplace transform of a positive measure. Its logarithm is convex in $g$. The convexity inequality holds for arbitrarily large $b_0$ of both signs, forcing the Jensen gap of $m$ to vanish. Hence $m$ is affine and, by centering, linear. A zero-variance coordinate is zero. Restoring all scales and regressing $G$ onto $Z$ now gives
\[
 \E[Y\mid G]=M_*\sqrt\Lambda G,\qquad K_*=M_*\Lambda M_*^\top.
\]
This contradicts \eqref{eq:loss} along the original sequence. Notice that only a Gaussian difference in the limiting kernel experiment was hypothesized.

Finally, a non-Gaussian vector has Gaussian projections on a Lebesgue null set of directions in this setting \citep[see also Theorem 3.2 of][]{cuesta}. Indeed a positive-measure set would contain a basis. H\"older then gives all linear exponential moments, making the characteristic function real analytic. Equality with the matching Gaussian on a positive-measure set would give equality everywhere. For a non-Gaussian projection, the shifted Gaussian convolution is entire in the shift, by domination on compact complex sets. If its residual vanished identically, the convolution would agree with that of a centered Gaussian of variance $(\E C^0)^{-2}-1$. The Fourier transform of the smoothing kernel has no zeros, a contradiction. Its zeros therefore have measure zero in the shift. Weak convergence of bounded kernels and Fubini finish the proof.
\end{proof}

\section{Local directions and the spectral cutoff}
\label{app:der}

\subsection{Normalization and passage to the weak derivative}

For $\delta\to0$, the singular values of $M$ tend to one since all are at most one and their squared sum tends to the dimension. Apply the left orthogonal factor in a polar decomposition in reverse to the output so that $M$ becomes positive symmetric. This rotates the probes without changing their joint law. From now on only $\norm K_F^2\ge\tr\Lambda^2$ is used in these coordinates. Linear projection then gives \eqref{eq:polar} with $u_t=(h-M\id)/t$. Pass to a subsequence where $u_t\rightharpoonup u$ and $C_t=\E u_tu_t^\top\to C$. We have $\tr C=1$ and $C\succeq\E uu^\top$ by lower semicontinuity. Let $D_t$ have entries $\bkt{u_{t,i}}{\TT u_{t,j}}$ in Gaussian $L^2$. Then
\begin{equation}
 K=M\Lambda M+t^2 D_t=\Lambda+t^2 W_t+O(t^4),\qquad
 W_t=D_t-\tfrac12(C_t\Lambda+\Lambda C_t).
 \label{eq:W}
\end{equation}
Compactness gives $D_t\to(\bkt{u_i}{\TT u_j})_{ij}$. Expanding the squared Frobenius norm yields
$\sum_i\rho_i^2 C_{ii}-\sum_i\rho_i\bkt{u_i}{\TT u_i}\le0$.
The unaccounted trace in $C$ costs at least $s^2(1-\norm u_2^2)$, proving \eqref{eq:quad}. The same proof uses the minimum correlation in higher dimension.

For a kernel of one or two frames with bounded first and second derivatives, the quadratic Taylor remainder of its expectation is $O(t^2)$, since $\E\norm{Y-Z}^2=O(t^2)$. The part linear in $u_t$ converges after division by $t$ by weak convergence, conditioning the gradient on the corresponding frame. This holds for the shifted kernels, their products, and at any fixed frequency for characteristic functions. The limiting kernel derivatives are real analytic in all probe coordinates and shifts. On a sufficiently small complex neighborhood of any real parameter the integrand is bounded by a polynomial times $(1+\norm{u(Z_0)}+\norm{u(Z_1)})$ times an arbitrarily small positive quadratic exponential of the inputs. Cauchy--Schwarz gives a locally integrable majorant. All these arguments use $L^2$ only.

In particular, if $m\eps\to\infty$, \eqref{eq:row} gives errors $o_{\PP}(t)$ for bounded averages on the alternatives. If a tested population statistic has a nontrivial first derivative, the zero set of this derivative has probe probability zero. For almost every fixed probe the miss probability at an $o(t)$ threshold tends to zero, and bounded convergence gives the same conclusion over the probe. For a test of several discrepancies, a nonvanishing miss probability thus forces every tested derivative to vanish identically. A plug-in estimate used below has error $o_{\PP}(t)$ uniformly over probes, so the argument also applies there.

\subsection{Mixed terms and the paired bit}

Expectations of $A$ and $AC$ equal those obtained by replacing the bit by its conditional success probability. Suppose the derivative of the population covariance vanishes. By analyticity it vanishes for every real pair of shifts. Take the Fourier transform in both shifts. The kernels and their first derivatives are integrable in the shifts, and the multiplying velocities have finite first moments. Fubini therefore applies. Dividing by the two nowhere-zero Gaussian factors, we obtain zero first variation of the joint characteristic function of the sum and difference minus the product of their marginal characteristic functions, at all frequencies.

To expand this identity, let $x,y$ be the two vector frequencies and use $X=(I+\Lambda)x$, $U=(I-\Lambda)y$. The joint null characteristic function is
$\chi_0=\exp(-x^\top(I+\Lambda)x-y^\top(I-\Lambda)y)$.
For the first endpoint, Gaussian regression and the Hermite generating function yield
\[
 \frac{\E[u_i(Z_0)\exp(\ii x^\top S+\ii y^\top D)]}{\chi_0}
  =\sum_{\ell\ge2}\ii^\ell P_{\ell,i}(X+U)
\]
at the identity encoder. The second endpoint has $X-U$. The series converge absolutely on compact sets by Cauchy--Schwarz and $\sum_\mu |z^\mu|^2/\mu!=e^{\norm z^2}$. Differentiation of the exponential supplies the factors $\ii(x+y)$ and $\ii(x-y)$. After division by $\chi_0$, the marginal product removes precisely the pure terms in \eqref{eq:mixed}.

Fix a multi-index $\gamma$ with $|\gamma|=\ell+1\ge3$, and let
\[
 g_i=\frac{u_{i,\gamma-e_i}}{\sqrt{(\gamma-e_i)!}},
 \quad a_i'=\frac1{1+\rho_i},\quad b_i'=\frac1{1-\rho_i},
 \quad d_i=\frac{(b_i'-a_i')g_i}{\gamma_i}
 \qquad(\gamma_i>0).
\]
Indices with $\gamma_i=0$ are omitted. The coefficient of $X^{\gamma-\nu}U^\nu$ in \eqref{eq:mixed}, divided by $2\binom\gamma\nu$ for $\nu\le\gamma$ and $|\nu|=2$, gives
\begin{equation}
 \sum_i a_i' g_i+\sum_i\nu_i d_i=0 .
 \label{eq:slots}
\end{equation}
Indeed the $X_i$ and $U_i$ prefactors have relative binomial weights $1-\nu_i/\gamma_i$ and $\nu_i/\gamma_i$. List each coordinate $\gamma_i$ times. Pair any two distinct slots in turn with the same third slot and subtract the two equations. All $d_i$ have the same value $d_*$. Substitution gives
\[
 \left(2+\sum_i\frac{\gamma_i a_i'}{b_i'-a_i'}\right)d_*=0 .
\]
Every correlation is positive, so all $g_i=0$. This holds in every degree and contradicts $u\ne0$.

\subsection{Marginal fits}
\label{app:fits}

For the sum fit, the comparison Gaussian has covariance $2(I+\Lambda)+O(t^2)$ by \eqref{eq:W}. A zero first derivative after fitting implies the first sum identity in \eqref{eq:blind}, by transforming in $a$ and keeping the pure $X$ terms above. For the difference fit the estimated variance requires more care. Write
\[
 F(z)=\E f_z(w^\top D),\qquad q_0=2w^\top(I-\Lambda)w,\qquad c_0=(1+q_0)^{-1/2}.
\]
A dot denotes the limiting first variation. The comparison function is $G(F(0)^{-2}-1,z)$. Taking the Fourier transform in $z$ of its derivative and dividing by the common kernel and Gaussian factors gives
\begin{equation}
 2\sum_{\ell\ge3,\ \ell\ {\rm odd}}\ii^{\ell+1}\xi^{\ell+1}
     w^\top P_\ell((I-\Lambda)w)
 =\xi^2 c_0^{-3}\dot F(0) .
 \label{eq:fit}
\end{equation}
Here the left side follows from \eqref{eq:mixed} with $x=0$ and $y=\xi w$, and the right side uses the derivative of $F(0)^{-2}-1$. The degrees do not intersect. This proves the second identity in \eqref{eq:blind}. On $x_1x_2\ne0$ and $r\ne s$ the two equations have independent rows for odd $\ell$. Polynomial continuation gives $P_\ell=0$ for those degrees. A standard Gaussian encoded marginal also imposes $x^\top P_\ell(x)=0$ by differentiating the single-frame characteristic function. Combined with the sum identity this forces $P_\ell=0$ at every degree in two dimensions.

For even $\ell$, in a mixed group $\gamma=(p+1,q+1)$ the sum equation reads $g_1/(1+r)+g_2/(1+s)=0$. A group with only one occupied coordinate is zero. Thus the field on the mixed group is a scalar multiple of
$(\He_p(x)\He_{q+1}(y),-c_+\He_{p+1}(x)\He_q(y))$.
For multiplier one the cost divided by $p!q!$ equals
\begin{equation}
 (q+1)r(r-r^p s^{q+1})+(p+1)c_+^2s(s-r^{p+1}s^q).
 \label{eq:cost}
\end{equation}
Both summands are positive for $q\ge1$. For $q=0$ this is $\HH_\ell(c_+)$. Different groups contribute additively by orthogonality. In the notation of \citet[Propositions 3--4 and Appendix B.5]{wang}, the weighted tower value is
$Q_w(b^{(j)})=w_1(r^{j-1}s-r)/j+w_2(r^j-s)$.
Accordingly $\HH_j(c)=-j Q_{(r,c^2s)}(b^{(j)})$. The choice of $c_+$ comes from the law of the sum. Ordinary Gaussian preservation would instead use $c=1$. If every even cost is positive, any nonzero limit has strictly positive total cost, contradicting \eqref{eq:quad}. This argument requires no uniform gap over spectra.

\subsection{Geometry and computation of the spectral boundary}
\label{app:curve}
Let $H_j(r,s)=\HH_j((1+s)/(1+r))$. The exact sign test can be implemented by finding the first even $j\ge2$ such that
\begin{equation}
 H_{j+2}-H_j
 = 2 c_+^2s^2+s r^j\{(1-r^2)(1+j c_+^2)-2r^2 c_+^2\}\ge0 .
 \label{eq:diff}
\end{equation}
The expression in braces is increasing in $j$. While negative, its product with $r^j$ is strictly increasing. Once nonnegative, the whole difference is positive. Thus this first $j$ minimizes $H_j$ over the even degrees. Doubling followed by bisection takes logarithmically many sign comparisons in the minimizing degree. This counts comparisons of exact real expressions and does not bound the precision required near a zero.

\begin{proof}[Proof of Corollary~\ref{cor:curve}]
For fixed $s\in(0,1)$ and $r\in(\sqrt s,1)$, write
\[
 \frac{H_j(r,s)}{r^2}=1-sr^{j-2}-
 j s(1+s)^2\,\frac{r^{j-2}-s/r^2}{(1+r)^2}.
\]
For $j\ge4$ this decreases strictly, since $r^{j-2}/(1+r)^2$ increases and $s/[r^2(1+r)^2]$ decreases. For $j=2$ and $s\le1/3$ the cost is positive because $2c_+^2s(1-s/r^2)<1-s$. For $s>1/3$ the last fraction increases, by $s(1+2r)>r^3$. At $r=\sqrt s$ every cost is positive. At $r=1$ the continuous extension is $(1-s)(1-js(1+s)^2/4)$, strictly negative for some even $j$. Each degree thus gives at most one threshold. The least of the thresholds below one is attained, since locally below $r=1$ only finitely many degrees with $r^j>s$ can contribute. This also gives continuity in $s$ inside $(0,1)$. Indeed a strictly negative witness at some $r<1$ persists in a neighborhood, and on the resulting compact range the finitely many crossing functions are continuous by strict monotonicity.

For $s\to0$, take $r=1-As$ with $A>0$ fixed and $x=js$. Since $xr^j\le x e^{-Ax}\le1/(Ae)$, all $H_j\ge r^2-s-c_+^2/(Ae)$, strictly positive eventually for $A>1/(4e)$. For $A<1/(4e)$ choose even $j$ with $js\to1/A$. Then $H_j\to1-1/(4Ae)<0$. This proves the first asymptotic. At $r=R(s)$ any witnessing $j$ satisfies $x\exp(-A_s x)\ge(r^2-s)/c_+^2$ where $A_s=(1-r)/s\to1/(4e)$. The right side tends to four, the limiting maximum on the left. Uniform tail decay and uniqueness of that maximum force $js\to4e$.

For $s\to1$, put $r=1-A(1-s)$ with $0<A<1/2$. At degree two,
$H_2=(4A-1)(1-s)+O((1-s)^2)$. For $A>1/4$ we also have $r^4<s$ eventually, excluding every higher degree. The two signs at degree two give the second asymptotic.
\end{proof}

\section{Tests, level and uniform power}
\label{app:tests}

\subsection{A spectrum-free level bound}
Work under $H_0$ conditional on all probes. Rotate into the input basis in the proof. The standardized sum and change, denoted $U,V$, are independent standard Gaussian vectors. The left and right endpoints have coordinates $a_j U_j\pm b_j V_j$, with $a_j^2=(1+\rho_j)/2$, $b_j^2=(1-\rho_j)/2$ and positive square roots. Let $F_i$ be the same function of the edge and its independent coin at every time, with $\E[F_i\mid S_i]=0$, $\E F_i^2\le1$. After integrating out the coin, expand this function in the normalized product Hermite basis with coefficients $c_{\mu,\nu}$, so $c_{\mu,0}=0$ and $\sum |c_{\mu,\nu}|^2\le1$. The endpoint projections have coefficients
\[
 h_\gamma^\pm=\sum_{\nu\le\gamma,\ |\nu|>0}
     \sqrt{\binom\gamma\nu}\,a^{\gamma-\nu}(\pm b)^\nu c_{\gamma-\nu,\nu}.
\]
This follows by expanding the generating function of the Hermite basis of each endpoint. For $\gamma\ne0$,
\[
 |h_\gamma^\pm|^2\le(1-a^{2\gamma})\sum_{\nu\le\gamma}|c_{\gamma-\nu,\nu}|^2,
 \qquad 1-a^{2\gamma}\le 1-\rho^\gamma .
\]
At start-time lag $k\ge1$ the covariance equals $\sum_\gamma h_\gamma^- h_\gamma^+(\rho^\gamma)^{k-1}$, including the shared endpoint when $k=1$. Summing the absolute bounds over $k$ gives at most one. Therefore $\var(\bar F)\le3/m$.

Apply this to $A_i(C_i-\E C_i)$, $C_i-\E C_i$ and $C_i^0-\E C_i^0$. The fitted function $c\mapsto c\exp(-z^2 c^2/2)$ is 1-Lipschitz on $[0,1]$ for the allowed $z$. Since $\bar A\le1$, both $\net Q$ and $\net R$ have null $L^2$ norm at most $2\sqrt{3/m}$. The union bound gives the claimed level of the paired rule. If the logger computes the four rounded means on site, the errors of $\net Q$ and $\net R$ are at most $3/m$ and $2/m$, respectively. With the proposed threshold increase the miss event only enlarges the required population tolerance by $6/m$.

\subsection{A rule using the count}
For three tests put $\zeta=\alpha/3$. Reject if any of
\begin{align}
 |\net R|&>\sqrt{12/(\zeta m)},\notag\\
 |\net U|&>7\sqrt{V_\rho/(\zeta m)},\label{eq:thresholds}\\
 \net H=2-\frac1{2m}\sum_{i<m}\min(\norm{D_i}^2,\sqrt m)-(r+s)
   &>(16+\sqrt{8V_\rho/\zeta})/\sqrt m \notag
\end{align}
holds. For the faster count rate on the complement of the hard set and for Gaussian marginals use just the first two with $\zeta=\alpha/2$. The projection $\Pi_{[0,4]}$ is the Euclidean projection onto $0\preceq V\preceq4I$ in Frobenius norm. The function $G$ is 1-Lipschitz in its nonnegative variance argument for $|a|\le1$. Under the null $\E\norm{D_i}^4\le32$, since $\cov(D)\preceq2I$. Using \eqref{eq:row}, the second statistic has $L^2$ norm at most $(1+\sqrt{32})\sqrt{V_\rho/m}$. Truncation in the third adds bias at most $16/\sqrt m$, and the variance is at most $8V_\rho/m$. These and the paired-rule calculation prove the size bound.

For local alternatives, $D_i=M D_i^0+t D_i^u$ with $D_i^0=Z_i-Z_{i+1}$ and $D_i^u=u_t(Z_i)-u_t(Z_{i+1})$. If $m^{-1/2}=o(t)$ then
\begin{equation}
             \widehat V_S=2(I+\Lambda)+o_{\PP}(t) .
 \label{eq:plug}
\end{equation}
Indeed the centered empirical covariance of $D_i^0$ fluctuates by $O_{\PP}(m^{-1/2})$, and the empirical second moment of $t D_i^u$ is $O_{\PP}(t^2)$ by its mean trace. The cross term without $t$ has mean zero by orthogonality and Gaussian regression. Truncate $\norm{D_i^0}$ at $m^{1/4}$. The discarded part tends to zero in $L^1$ by Cauchy--Schwarz and the Gaussian tail. The retained product has second moment $O(\sqrt m)$, so its centered mean tends to zero in $L^2$ by \eqref{eq:row}. Projection cannot enlarge the error to the target. This proves \eqref{eq:plug} with no fourth moment assumption under the alternative.

For the quadratic rate suppose $m\eps^2\to\infty$. Set $\lambda_1\ge\lambda_2$ to be the eigenvalues of $K$. We have $\lambda_1\le r$ and $\lambda_1^2+\lambda_2^2\ge r^2+s^2$. Hence
\begin{equation}
 H_*=\tr K-r-s\ge c_\rho(r-\lambda_1)\ge0 .
 \label{eq:trace}
\end{equation}
Indeed the concave function $x+\sqrt{r^2+s^2-x^2}$ on $[\sqrt{(r^2+s^2)/2},r]$ lies above the chord between its endpoint values, with a strictly negative chord slope. Now $\E\widehat H\ge H_*$ and
\[
 \var(\widehat H)\le C_\rho(1+\sqrt m\,t^2)/m .
\]
To see the latter, use $\min(x+y,b)\le x+\min(y,b)$ on $2\norm{MD_i^0}^2+2t^2\norm{D_i^u}^2$, then $\min(y,\sqrt m)^2\le\sqrt m\,y$ and \eqref{eq:row}. Both the standard deviation and threshold are $o(t^2)$. A nonvanishing miss probability forces $H_*=o(t^2)$ on a corresponding subsequence. In \eqref{eq:W}, the spectral gap $r-s>0$ gives $\lambda_1=r+t^2 W_{t,11}+O(t^4)$ by the two-by-two eigenvalue formula. Therefore
\[
 o(1)=\bkt{u_{t,1}}{(rI-\TT)u_{t,1}}\ge (r-r^2)\norm{u_{t,1}}_2^2 .
\]
Thus $u_1=0$, and the sum identity in \eqref{eq:blind} then forces $u_2=0$, contradicting \eqref{eq:quad}.

\paragraph{Uniformity.}
If the worst miss probability failed to vanish along sequences with $m\eps^\kappa\to\infty$ for the asserted exponent $\kappa$, select encoders with misses bounded below. Pass to a subsequence with $\delta$ bounded below or $\delta\to0$. In the first case Lemma~\ref{lem:far} and \eqref{eq:row} give a contradiction. In the second, the paired calculation or \eqref{eq:plug} and the relevant local contradiction apply. In particular some finite constant multiple of $\eps^{-\kappa}$ suffices for any fixed miss target, since otherwise a violating sequence with divergent multiples could be chosen. This compactness argument does not give useful numerical constants for power.

\subsection{Population control with slack in prediction}\label{app:pop}
Write $U=(Y_0,Y_1)$, $V_U=\cov(U)$ and let $\nu$ be the law of $a v$ for a standard normal $a$ and independent $v$ uniform on the unit sphere in $\R^4$. Define
\[
 J_{\rm pair}=\int\left|\E e^{\ii\omega^\top U}
     -\exp(-\omega^\top V_U\omega/2)\right|^2\dd\nu(\omega).
\]
The covariance uses the encoder's own $K$. For either discrepancy the first inequality of \eqref{eq:population} follows by coupling to an orthogonal encoder. In fact the singular values $\sigma_i$ of $M$ lie in $[0,1]$ and polar decomposition gives $O\in O(2)$ with $\E\norm{Y_0-OZ_0}^2=2\sum_i(1-\sigma_i)\le2\delta$. Under the coupling of pairs, Lipschitz bounds for the kernels, their products and the fit in $\net R$ give $|Q|+|R|\le C\sqrt\delta$. The covariance of the pair differs from the orthogonal one by at most $C\sqrt\delta$ in Frobenius norm by Cauchy--Schwarz. Thus the absolute characteristic-function residual is at most $C(\norm\omega+\norm\omega^2)\sqrt\delta$, square integrable in frequency.

For the reverse inequality suppose a sequence with $\delta>0$ satisfies $D+(L-L_0)_+=o(\delta)$. If $\delta$ stays bounded below along a subsequence, the contradiction in Lemma~\ref{lem:far} is unchanged since the loss excess tends to zero. For $D_{\cA}$ the limiting residual $R$ would be nonzero almost everywhere, contrary to bounded convergence. For $J_{\rm pair}$ use the same weak limit and $K_n\to K_*$ from the lemma. Bounded convergence gives a zero limiting integral. The frequency law has full support, so continuity forces the limiting pair to be Gaussian and in particular its difference to be Gaussian, the excluded case.

Otherwise $\delta=t^2\to0$. The $o(t^2)$ excess does not change \eqref{eq:quad}. Make the polar rotation, which preserves both discrepancies by isotropy. For $D_{\cA}=o(t^2)$, Fatou's lemma applied to $|Q/t|^2$ gives a zero mixed variation for almost every probe. The analytic and slot argument of Appendix~\ref{app:der} forces $u=0$. For $J_{\rm pair}=o(t^2)$, the covariance term has zero first variation by \eqref{eq:W}. The same Fatou argument at each fixed frequency gives zero first variation of the joint characteristic function $\nu$-almost everywhere and hence everywhere by continuity. In sum and change coordinates, after division by the null characteristic function, each homogeneous part in \eqref{eq:mixed} therefore vanishes, in particular its mixed part. This is the same contradiction. It proves \eqref{eq:population} without providing an explicit constant for the reverse inequality.

\subsection{An adaptive upper bound on the null variance and the joint count}
\label{app:joint}
\begin{proof}[Proof of Proposition~\ref{prop:joint}]
Use $\zeta=\alpha/3$. Write
\[
 \lambda_-=\lambda_{\min}(\overline{DD^\top}),\qquad
 b_-=\min(1,\zeta\lambda_-/2),\qquad
 \widehat V=1+2/b_-
\]
with infinite last value when $b_-=0$. Reject if $|\widehat R|>\sqrt{12/(\zeta m)}$ or the absolute value of the relevant residual, $\widehat U_\times$ for the modified bit or $\widehat U$ for the original, exceeds $7\sqrt{\widehat V/(\zeta m)}$.

Under any null choose a unit eigenvector $e$ of $\cov(D)$ for the eigenvalue $2(1-r)$. It is needed only in the proof. The Rayleigh principle and Markov's inequality give
\[
 P_0(\widehat V<V_\rho)\le
 P_0(e^\top\overline{DD^\top}e>2(1-r)/\zeta)\le\zeta ,
 \qquad V_\rho=1+2/(1-r).
\]
Let $p_*=G(v^\top\cov(S)v,a)$. Conditional on the probes, $B_i-p_*C_i$ is centered under the null by independence of $S_i,D_i$. It has absolute value at most one. By \eqref{eq:row}, its average has $L^2$ norm at most $\sqrt{V_\rho/m}$. The replacement of $p_*$ by the fitted value costs at most $\sqrt{32V_\rho/m}$ in $L^2$ since $\bar C\le1$. The same bound for $\net U$ was shown above. Compare first against the deterministic threshold with $V_\rho$, then add the event $\widehat V<V_\rho$ and the rejection by $\widehat R$. This costs at most $3\zeta$ with no independence assumption on the random threshold.

For power, Lemma~\ref{lem:far} still handles alternatives bounded away from linearity. In the local regime with $m\eps\to\infty$, the unprojected second moment estimate in the proof of \eqref{eq:plug} gives $\lambda_-\to 2(1-r)>0$ in probability. Thus the threshold is $o_{\PP}(t)$ for each fixed spectrum. This completes the adaptation for the original two-fit rule wherever its first-order argument applies.

For the modified bit the population residual is
\[
 \E[AC]-G(v^\top\cov(S)v,a)\E C
 =\cov(A,C)+\big[\E A-G(v^\top\cov(S)v,a)\big]\E C.
\]
Here the expectation is conditional on the probe, and $\E B=\E[AC]$ by the extra coin. The sample error is $o_{\PP}(t)$ by \eqref{eq:row} and \eqref{eq:plug}. A persistent miss forces the analytic first variation of this display to vanish identically. Set $w=0$ after that identity is established. The covariance is then identically zero and $C=f_z(0)>0$, so the derivative of the bracket vanishes for every $v,a$. The bracket itself is zero at the null. Returning to general $w,z$ leaves zero covariance variation, contradicting \eqref{eq:slots} and \eqref{eq:quad}. The uniform power argument above gives the asserted upper rate. The lower bound follows from the full path by data processing.
\end{proof}

\paragraph{A single probe check.}
For the map W of Appendix~\ref{app:exp} before its final rotation take $v=(0,1/2)$, $a=1/2$, $w=(1/2,0)$, $z=0$, and set $q=(1+s)/2$, $b=(1-r)/2$. The sum and change kernel means both have zero derivative at $t=0$. In the representation by independent normals $U,V,X,Y$ there, the sum projection changes at velocity $-c_+[(1-b)\He_2(U)+b\He_2(X)]$, and the change projection at $\sqrt{(1-b)(1-q)}UY+\sqrt{bq}XV$. Averaging the product derivative and integrating by parts in $V$ and $X$ gives
\[
 \left.\partial_t \E B\right|_0
 =(q-c_+b)\E f'_{1/2}(\sqrt q V)\,\E[\He_2(X) f_0(\sqrt b X)]
 =-(q-c_+b)\frac{G(q,1/2)}{2(1+q)}\frac{b}{(1+b)^{3/2}}.
\]
The true variance used in the Gaussian fit has zero derivative here. At the experimental spectrum the displayed derivative is about $-0.0007944$. The supplementary quadrature check evaluates the population expression directly. A nonzero derivative at one probe is consistent with very low power at moderate path lengths.

\section{Complete-path bounds and the hard encoders}
\label{app:field}

\subsection{A change-of-variables estimate}
For a coordinate with correlation $b\in(0,1)$ write $R_b=(b^{|i-j|})_{0\le i,j\le m}$. Its spectrum lies in $[(1-b)/(1+b),(1+b)/(1-b)]$ by the row sum bound applied to $R_b$ and its tridiagonal inverse. Equivalently the inverse quadratic form is $x_0^2+\sum_{i<m}(x_{i+1}-b x_i)^2/(1-b^2)$. Hence the precision $P$ of the full path and its covariance have uniformly bounded operator norms.

For a smooth map $\id+u$ on each frame with $\norm{Du}_\infty\le1/2$ and at most polynomial growth, let $U=(u(Z_i))_{i=0}^m$. Change of variables gives
\begin{align}
 \KL(\mathcal L(Z+U)\Vert\mathcal L(Z))
  &=\E\left[ Z^\top P U+\tfrac12 U^\top P U
           -\sum_i\log\det(I+Du(Z_i))\right]\notag\\
  &\le C(m+1)\E[\norm{u(Z_0)}^2+\norm{Du(Z_0)}_F^2].
 \label{eq:kl}
\end{align}
In this display $Z$ is the stacked path. Gaussian integration by parts cancels $\E Z^\top P U$ with the sum of the expected traces. For a possibly nonsymmetric matrix $A$ with $\norm A_\op\le1/2$, the determinant remains positive along $I+xA$ for $0\le x\le1$. Integrating $\tr((I+xA)^{-1}A)$ gives $|\log\det(I+A)-\tr A|\le C\norm A_F^2$ by the resolvent identity. This proves \eqref{eq:kl}.

\subsection{The complete-path rate}
For general whitening take
\[
 h(x,y)=(x,\sqrt{1-\eps}\,y+\sqrt{\eps/2}(x^2-1)).
\]
It is whitened, $\delta=\eps$ and $K_{22}=s+\eps(r^2-s)>s$, with $K_{11}=r$. Conditional on the slow coordinate path, the fast coordinate path is shifted and rescaled Gaussian. Its mean vector has second moment matrix $\eps R_{r^2}$. The full KL to the identity null equals
\[
 \tfrac12[(m+1)(-\eps-\log(1-\eps))+\eps\tr(R_s^{-1}R_{r^2})]\le C(m+1)\eps .
\]
Pinsker's inequality and data processing show that no listed observation can achieve the error targets when $(m+1)\eps$ is small enough.

For the Gaussian marginal promise, take $\HH_j(1)<0$ with $j$ even. Fix a smooth radial cutoff $\chi$, equal to one on the unit ball and zero outside the ball of radius two, taking values in $[0,1]$. As in the Gaussian-preserving construction of \citet{wang}, set
\[
 V_R(x,y)=\varphi(x,y)^{-1}(-\partial_y,\partial_x)
   [\chi((x,y)/R)\varphi(x,y)\He_{j-1}(x)].
\]
Then $\divg(\varphi V_R)=0$. The field is even, centered by integration by parts, and orthogonal to linear functions. As $R\to\infty$ it converges in Gaussian $L^2$ to $w_{j,1}$, using $(\partial_x-x)\He_{j-1}=-\He_j$. For fixed large $R$ normalize to $\norm V_2=1$. By continuity of the quadratic form $\QQ(V)<0$. Its time-$\tau$ flow $\Phi_\tau$ preserves $\varphi$ by differentiating $\varphi(\Phi_\tau)\det D\Phi_\tau$. The flow is the identity off a compact set and $\Phi_\tau=\id+\tau V+O(\tau^2)$ uniformly with one derivative. Thus $M_\tau=I+O(\tau^2)$ and the residual off the linear functions is $\tau V+O_{L^2}(\tau^2)$. Using the row normalization from whitening and the fact that squared off-diagonal entries of $M_\tau$ are $O(\tau^4)$ gives
\[
 K_{ii}=\rho_i-\tau^2\bkt{V_i}{(\rho_i I-\TT)V_i}+O(|\tau|^3),\qquad
 \delta=\tau^2+O(|\tau|^3),\quad L-L_0=2\tau^2\QQ(V)+O(|\tau|^3).
\]
Choose $\tau^2=3\eps/2$. For small $\eps$ the alternative is admissible with strict loss improvement. Equation~\eqref{eq:kl} yields KL at most $C(m+1)\eps$, completing Theorem~\ref{thm:strict}.

\subsection{One construction on the closed hard set}
\label{app:construct}

Fix a witnessing even $j$. Choose a larger even $l$ with $r^l\le s$, so $\HH_l(c_+)>0$. Put
\[
 \lambda^2=\frac{-(j-1)!\HH_j(c_+)}{(l-1)!\HH_l(c_+)},\qquad
 W_c=w_{j,c}+\lambda w_{l,c_+},\qquad
 \kappa=\norm{W_{c_+}}_2^2,\quad t^2=\frac{3\eps}{2\kappa}.
\]
Use the nonnegative square roots. Here $\norm{w_{j,c}}_2^2=(j-1)!(1+jc^2)$ and cross terms between different degrees vanish. When $\HH_j(c_+)=0$, $\lambda=0$. Let
\[
 R=\sqrt{64\log(1/t)},\qquad V(z)=\chi(z/R)W_c(z),\qquad |c-c_+|\le t.
\]
For each fixed derivative order $a$, $|D^a V(z)|\le C_a(1+\norm z)^l$ with constants independent of $t,c$. For $a=0,1$,
\begin{equation}
 \left\|(1+\norm Z)^2 D^a(V-W_c)(Z)\right\|_2\le Ct^4.
 \label{eq:tail}
\end{equation}
Indeed on $\norm z\ge R$ take $e^{-R^2/4}=t^{16}$ out of the squared Gaussian integral, leaving an integrable polynomial times a Gaussian. Set $\mu=\E V=O(t^4)$, $V^\circ=V-\mu$, $C=\E V^\circ(V^\circ)^\top$ and
\[
 g_\sigma(z)=z+\sigma V(z),\quad B=(I+t^2C)^{-1/2},\qquad h_t=B(g_t-t\mu).
\]
The family $g_\sigma$ for $|\sigma|\le t$ consists of smooth global diffeomorphisms by contraction, since $t\norm{DV}_\infty\le Ct(1+2R)^l=o(1)$. By evenness $\E VZ^\top=0$. Hence $h_t$ is exactly centered and whitened, $M=B$, and
\[
 K=B(\Lambda+t^2(\bkt{V_i^\circ}{\TT V_j^\circ})_{ij})B^\top,\qquad
 \delta=t^2(\kappa+O(t)).
\]
Using $B=I-t^2 C/2+O(t^4)$, orthogonality of the two degrees, and \eqref{eq:tail}, uniformly over $c$,
\begin{equation}
 L-L_0=2t^2(j-1)!\left[\HH_j(c)-\HH_j(c_+)\right]+O(t^4).
 \label{eq:match}
\end{equation}
Since $r^2-r^js>0$ we have $r^j>s$, so $\HH_j'(c_+)=2jc_+s(s-r^j)<0$. The signs in \eqref{eq:match} are opposite at $c=c_+\pm t$. A root exists by continuity. Choose one before observing the probe or path. This gives $L=L_0$, $\delta/\eps\to3/2$, and $\norm{Dh_t-I}_\infty\to0$. There is no assumption that $K=\Lambda$.

We can remove the final affine normalization at small cost. Write $g_t^{-1}\circ h_t=\id+u$. The inverse Lipschitz constant is bounded, $\norm{g_t(z)}\le \norm z+o(1)$, and $t\norm\mu=O(t^5)$. Thus
\[
 \norm{u(z)}\le Ct^2(1+\norm z),\qquad
 Du(z)=[Dg_t(z+u(z))]^{-1}\big(B Dg_t(z)-Dg_t(z+u(z))\big).
\]
Since $\norm{D^2g_t}_\infty=o(1)$ this gives $\norm{Du(z)}\le Ct^2(1+\norm z)$, and directly $\norm{Du}_\infty=o(1)$ from $Dg_t\to I$ uniformly. By invariance under inverse transformation and \eqref{eq:kl},
\begin{equation}
 \KL(\mathcal L(h_t(Z_{0:m}))\Vert\mathcal L(g_t(Z_{0:m})))\le C(m+1)t^4 .
 \label{eq:affine}
\end{equation}
All subsequent comparisons with $\id$ will use the auxiliary map $g_t$, incurring $O(t^2\sqrt{m+1})$ total variation cost just once.

\paragraph{A pure boundary example.}
Set $r=2401/2500$, $a=16/25$, $b=129/200$, and $F_j(s)=\HH_j((1+s)/(1+r))$. Rational substitution gives $F_4(a)>0.00027$, $F_4(b)<-0.00016$, and on $[a,b]$,
\[
 F_4'(s)\le-r^4+\frac{4}{(1+r)^2}
 [4b^3+3(2-r^4)b^2+2(1-2r^4)a-r^4]<-0.0608.
\]
Hence the zero $s_*$ in this interval is unique. For $j=2,6,8,10$ we have $r^j>b$ and
$F_j(s)\ge r^2-r^j b-j((1+b)/(1+r))^2 b(r^j-a)>0.021$.
For $j\ge12$ use $r^{12}<a$. Thus only the fourth degree witnesses hardness at this point. A proof confined to strictly negative costs would miss it.

\section{Local density bounds and Gaussian bridges}
\label{app:bridge}

\subsection{Uniformity with a growing cutoff}
For each final $t$, fix the field $V$ and all the choices from Appendix~\ref{app:construct}. Use $P_\sigma$ for the path law of $g_\sigma(Z)$, $|\sigma|\le t$. It is a reversible Markov chain by invertibility. Denote the marginal density ratio to $P_0$ by $\psi_\sigma$ and the $k$-step transition ratio by $l_\sigma^{(k)}=p_\sigma^{(k)}/p_0^{(k)}$, writing $l_\sigma=l_\sigma^{(1)}$. Constants may depend on the fixed polynomial orders, spectrum, cutoff shape and indicated moment orders. They will be independent of $c,t,m,k$.

Let $F_\sigma=g_\sigma^{-1}$ and $d_\sigma=F_\sigma-\id$. Injectivity implies $F_\sigma=\id$ outside radius $2R$. The inverse relation gives
\[
 \norm{d_\sigma}_\infty+\norm{DF_\sigma-I}_\infty\le Ct(1+2R)^l=o(1).
\]
All fixed-order mixed spatial and parameter derivatives of $F_\sigma$ have a uniform polynomial envelope. Indeed differentiate $F_\sigma+\sigma V(F_\sigma)=\id$. The highest derivative is multiplied by $I+\sigma DV(F_\sigma)$ with bounded inverse. Every remaining factor is covered by induction, using $1+\norm{F_\sigma(y)}\le2(1+\norm y)$.

Set $\eta_t=t(1+2R)^{l+1}=o(1)$. With $e=z-\Lambda^k y$, $A=(I-\Lambda^{2k})^{-1}$ and $d=d_\sigma(z)-\Lambda^k d_\sigma(y)$,
\begin{align}
 \log l_\sigma^{(k)}(y,z)&=-e^\top A d-\tfrac12d^\top A d+\log|\det DF_\sigma(z)|,\notag\\
 |\log l_\sigma^{(k)}(y,z)|&\le C\eta_t(1+\norm e),\qquad
 |\log\psi_\sigma(y)|\le C\eta_t . \label{eq:log}
\end{align}
The marginal bound uses $\norm y\le2R$ where the map changes. Logarithmic derivatives of fixed orders have uniform polynomial bounds, also in $k$ since $\norm A_\op\le(1-r^2)^{-1}$. For some fixed $p$ we obtain
\begin{align}
 \tfrac12\le\psi_t\le2,\quad |\psi_t(y)-1|&\le Ct(1+\norm y)^p,\notag\\
 |l_t(y,z)-1|&\le Ct(1+\norm y+\norm z)^p e^{C\eta_t(1+\norm{z-\Lambda y})}. \label{eq:lt}
\end{align}
Here we used the mean value theorem. In particular, with $s_f=\partial_\sigma\log l_\sigma|_0$, one has
\begin{equation}
 \norm{\psi_t-1}_{2,0}\le Ct,\quad
 \norm{l_t-1-ts_f}_{2,0}\le Ct^2,\quad
 b(y):=\int p_0(y,z)(l_t(y,z)-1)^2\dd z\le Ct^2(1+\norm y)^{2p}.
 \label{eq:single}
\end{equation}
The subscript $2,0$ denotes the $L^2(P_0)$ norm on the relevant record. These bounds follow by integrating the innovation $z-\Lambda y$, an independent centered Gaussian under $P_0$. For the second bound use the integral Taylor remainder with the second parameter derivative of the ratio. For any fixed path length the product of the ratios similarly has a second-order remainder in $L^2$ with a length-dependent constant. On paths of fixed length with maximum norm at most $\sqrt{B\log(1/t)}$ it is uniformly $1+o(1)$ by \eqref{eq:log}. Choose $B=16$. The bivariate Gaussian radial tail is $t^{B/2}$ and its perturbed counterpart is at most $t^{B/2+o(1)}$. Thus for each fixed length the exceptional probability is $o(t^4)$ under both laws, since $\norm{g_t-\id}_\infty=o(1)$.

\subsection{Projecting the two-frame score onto a sum}
\label{app:sum}
Let $X=(Z_0,Z_1)$ with precision $P_*$ and set $V_*=(V(Z_0),V(Z_1))$. The joint score is $S_V=(P_* X)^\top V_*-\divg V_*$. Its $L^2(P_0)$ difference from the score for $W_{c_+}$ is $O(t)$ by \eqref{eq:tail}, Gaussian regression and $|c-c_+|\le t$. The latter polynomial only defines a score here. It need not generate a global inverse. For each of its two blocks,
\[
 \divg\big(\varphi(I+\Lambda)^{-1}w_{j,c_+}\big)=0
\]
by the Hermite derivative identity and the definition of $c_+$. With $w=W_{c_+}$, integration by parts in the four input variables gives
\[
 \E_0[S_w e^{\ii\omega^\top(Z_0+Z_1)}]
 =2\ii\omega^\top\E_0[w(Z_0)e^{\ii\omega^\top(Z_0+Z_1)}]
 =2\ii e^{-\omega^\top(I-\Lambda^2)\omega/2}
 \omega^\top\E_0[w(Z_0)e^{\ii\omega^\top(I+\Lambda)Z_0}]=0.
\]
The last equality follows by the displayed divergence identity with frequency $(I+\Lambda)\omega$. Fourier uniqueness gives zero projection onto the sum. Using the two-frame $L^2$ Taylor bound we conclude
\begin{equation}
 \left\|\frac{dP_t|_{S_0}}{dP_0|_{S_0}}-1\right\|_{2,0}\le Ct^2,\qquad
 |p_t-p_0|\le Ct^2\sqrt{p_0}
 \label{eq:pdrift}
\end{equation}
for any single category of null probability $p_0$ and perturbed probability $p_t$. The second claim uses Cauchy--Schwarz and that the marking probability lies in $[0,1]$. No smoothness of the kernel is needed. The projection of the score onto $D_0$ is exactly zero because $(Z_0,Z_1)\mapsto(-Z_1,-Z_0)$ preserves the change and negates the score.

\subsection{Independent rows as a comparison}
\label{app:iid}

Take independent copies of an adjacent pair and fix a finite kernel with all retained null category probabilities positive. Denote the auxiliary one-row joint law of change and symbol by $P$ and the product of its margins by $Q$. By the two marginal estimates just proved, $\chi^2(Q\Vert P_{\rm null})=O(t^4)$, since the null has independent margins. The full one-row law converges in variation to the null. If the minimum null symbol probability is $b>0$, the conditional probabilities $p_a(d)$ and marginal probabilities $p_a$ under $P$ satisfy
\[
 \chi^2(P\Vert Q)=\sum_a\int \frac{(p_a(d)-p_a)^2}{p_a}\dd P_D(d)
      \le(4/b)\TV(P,Q)=o(1).
\]
For the singular values of the one-row likelihood kernel, $\lambda_0=1$ and $\sum_{i\ge1}\lambda_i^2=\chi^2(P\Vert Q)$. After uniformly permuting one column, \citet[Theorem 1 and Corollary 1]{jiao} give the second moment relative to $Q^{\otimes m}$ as
\[
 [x^m]\frac1{1-x}\prod_{i\ge1}\frac1{1-x\lambda_i^2}
 \le\prod_{i\ge1}(1-\lambda_i^2)^{-1}=1+o(1).
\]
For $mt^4\to0$ this proves vanishing TV in the independent-row comparison. In contrast, for the chain the event $\norm{\sum_iD_i}\le m^{1/4}$ has null probability tending to one and independent-row null probability tending to zero. No transfer from the latter experiment is used below.

\subsection{Bridge moments}
\label{app:bri}
Define $b_0(y)=\partial_\sigma\log\psi_\sigma(y)|_0$ and
\[
 s_*(y,z)=s_f(y,z)+\tfrac12(b_0(y)-b_0(z)),\qquad
 T_{ab}=\sum_{i=a}^{b-1}s_*(Y_i,Y_{i+1}),\qquad
 \mathcal I=\E_0 s_f^2.
\]
The forward score has conditional mean zero given its starting vertex. Detailed balance makes $s_*$ symmetric in its two arguments. Both scores change sign under simultaneous negation, since $g_{-\sigma}(y)=-g_\sigma(-y)$. The endpoint correction in $T_{ab}$ has uniformly bounded Gaussian moments of every fixed order.

Condition on up to four distinct anchor values $y$, including the endpoints of the intervals in each formula, all within a span of at most a fixed multiple of $n$. Write $\mathcal P(y)$ for a generic polynomial bound $C(1+\norm y)^C$ with fixed exponents. Under $P_0$, for $2\le p'<\infty$ fixed,
\begin{align}
 |\E_0[T_{ab}\mid y]|&\le\mathcal P(y),\notag\\
 \E_0[T_{ab}T_{cd}\mid y]&=|[a,b)\cap[c,d)|\,\mathcal I+O(\mathcal P(y)),\label{eq:bridge}\\
 \norm{T_{ab}}_{p'\mid y}+
 \left\|\sum_{i=a}^b Y_i\right\|_{p'\mid y}&\le C_{p'}\sqrt n\,\mathcal P(y).\notag
\end{align}
Here intervals of edges are half open. To prove the first two bounds, cut at the anchors. The bridges are conditionally independent. On a length $k$ bridge the derivative of the transition density divided by that density at zero is the conditional mean of the forward score sum. The second derivative divided by the density is the conditional mean of the squared sum plus the sum of the second log derivatives. For each fixed $k$ the exchanges of integration and differentiation are valid by \eqref{eq:log}. Products and their first two derivatives are bounded by polynomials times $\exp(C\eta_t\sum_i(1+\norm{Y_{i+1}-\Lambda Y_i}))$, integrable against the Gaussian bridge. The bounds on the resulting $k$-step derivatives at zero are uniform in $k$.

The stationary mean of a one-edge second log derivative is $-\mathcal I$ by normalization. On the bridge the sum of deviations from this stationary mean is $O(\mathcal P(y))$. In a coordinate of correlation $\rho$ the coefficient of the left endpoint at step $i$ in the conditional mean is $\rho^i(1-\rho^{2(k-i)})/(1-\rho^{2k})$, with the reflected formula at the right. Couple the conditional chain to the stationary chain by changing just these linear regressions to use the prescribed values. A mean value bound using polynomially bounded spatial derivatives and Gaussian moments then gives a summable geometric bound from either end. This proves the second moment formula on a single bridge. Cross terms between bridges use only conditional means. Adding back the telescoping endpoint corrections proves the first two statements.

For the last bound use the Gaussian gradient inequality $\norm{f-\E f}_{p'}\le C_{p'}\|\norm{\nabla f}\|_{p'}$ for a standard Gaussian. It follows by integrating from $G$ to an independent $G'$ along $\cos\theta\,G+\sin\theta\,G'$, whose derivative is independent of its value, then applying Jensen and Minkowski. Conditional covariance has bounded operator norm by the path bound. Each vertex enters at most two edges, whose gradients have bounded conditional moments up to $\mathcal P(y)$. Summing squared gradient norms proves the desired $\sqrt n$ bound. The conditional mean of the vertex sum is bounded by the same geometric regressions.

\section{Reversal and the projected score}
\label{app:rev}

\begin{lemma}\label{lem:score}
For the frozen fields of Appendix~\ref{app:construct},
$\|\E_0[S^f_{0:m}\mid\G_m]\|_{2,0}\le C m^{1/6}$, where $S^f_{0:m}$ is the sum of the forward scores.
\end{lemma}
\begin{proof}
It suffices to use $T_{0m}$ of Appendix~\ref{app:bri}, as the correction has bounded $L^2$ norm. Use two disjoint ordered windows of consecutive integer times. Their sizes and every cross-window distance are between $c_1n$ and $C_1n$ for fixed positive constants. Denote the uniform average over endpoint choices $a,b$ from the two windows by $\operatorname{av}$. Set
\[
 d_{ab}=Y_a+Y_b,\quad w_{ab}=\ind_{\{\norm{d_{ab}}\le\eta\}}/\PP(\norm{G+G'}\le\eta),
 \qquad 0<\eta\le n^{-1/2},
\]
where $G,G'$ are independent standard bivariate normals. This denominator is of order $\eta^2$. We use $\eta$ only at parameter zero. Write $w,w'$ for two candidate pairs and $y$ for all distinct anchor values. We have
\begin{align}
 |\E_0[(w-1)(w'-1)]|&\le C(r^{|a-a'|}+r^{|b-b'|}+r^{c_1n})
 &&\text{if }(a,b)\ne(a',b'),\notag\\
 \E_0[(1+w)(1+w')\mathcal P(y)]&\le C(1+\eta^{-2}\ind_{\{(a,b)=(a',b')\}}).
 \label{eq:anc}
\end{align}
For four different times, interpolate the anchor covariance to the identity. All its eigenvalues and their reciprocals stay bounded by the path spectrum bound. Differentiating the density along this line bounds the density difference by a Gaussian envelope times the sum of the correlations in the first line. Under independent anchors the centered product has mean zero. Integrating the two small balls costs $O(\eta^4)$, canceling the denominators. For a shared anchor, fix it first and integrate the two others, still paying two ball volumes. The first bound then needs only a constant. For identical pairs we have only one ball. These arguments allow any fixed polynomial factor in the second line.

In the squared norm of the average of $(1-w)T_{ab}$, condition on the anchors and use \eqref{eq:bridge}. Overlap length is at most $C_1 n$, and the fraction of pairs sharing one or both anchors is respectively $O(1/n)$ and $O(1/n^2)$. Averaging either geometric term in \eqref{eq:anc} costs $O(1/n)$. Thus
\begin{equation}
 \|\operatorname{av}(1-w_{ab})T_{ab}\|_2\le C(1+n^{-1/2}\eta^{-1}).
 \label{eq:wcost}
\end{equation}

\paragraph{An exact involution.}
Write $d=d_{ab}$. Let $\mathcal R$ replace $Y_i$ by $d-Y_{a+b-i}$ on $[a,b]$ only. It fixes both endpoints, reverses the list of signed increments there and has absolute Jacobian one. Let $u$ be the log ratio of the null path density after transformation to the density before. Put
\[
 W=(I-\Lambda)[2(I+\Lambda)]^{-1},\qquad
 C_{ab}=W\sum_{i=a}^{b-1}(Y_i+Y_{i+1}),\qquad
 u=d^\top C_{ab}-(b-a)d^\top Wd .
\]
Indeed the symmetrized one-coordinate transition log density has quadratic term
$-[(1+\rho^2)(x^2+y^2)-4\rho xy]/[4(1-\rho^2)]$.
Substitute $(d-y,d-x)$ and note the endpoint terms telescope. With $H=2e^u/(1+e^u)$, the measure $H\dd P_0$ is invariant under the involution. Testing against any bounded $\G_m$-measurable function shows that the conditional projection of $w_{ab}T_{ab}$ equals that of $w_{ab}F_{ab}$, where
\[
 F_{ab}=(1-H)T_{ab}+\tfrac12 H(T_{ab}+T_{ab}\circ\mathcal R).
\]
All terms are square integrable for fixed $n,\eta$. On the support of the weight the transformed values have norm at most one plus the norm of the reflected value. Thus the identity extends to square-integrable tests.

\paragraph{Expansion and cancellation.}
Let
\[
 B_{ab}=\sum_{i=a}^{b-1}(\nabla_1+\nabla_2)s_*(-Y_{i+1},-Y_i),
 \quad A_{ab}=\tfrac12(B_{ab}-C_{ab}T_{ab}).
\]
For anchors $y$ containing the two endpoints, \eqref{eq:bridge} bounds $\norm{C_{ab}}_{p'\mid y}$ and $\norm{T_{ab}}_{p'\mid y}$ by $C_{p'}\sqrt n\,\mathcal P(y)$, while $\norm{B_{ab}}_{p'\mid y}\le C_{p'}n\mathcal P(y)$ by summation. On $\norm d\le\eta$,
\begin{equation}
 F_{ab}=d^\top A_{ab}+R_{ab},\qquad
 \norm{R_{ab}}_{2\mid y}\le C n^{3/2}\eta^2\mathcal P(y).
 \label{eq:remainder}
\end{equation}
In fact $H=1+u/2+O(u^2)$ by a globally bounded second derivative. Symmetry and oddness cancel the constant term of $T_{ab}+T_{ab}\circ\mathcal R$, leaving $d^\top B_{ab}$ up to an $L^{p'}$ error bounded by $C_{p'} n\eta^2\mathcal P(y)$. Polynomial spatial derivative bounds through the second derivative of $s_*$ suffice. We have $\norm u_{p'\mid y}\le C_{p'}\sqrt n\,\eta\mathcal P(y)$ since $\sqrt n\,\eta\le1$. Conditional H\"older controls the products $u^2 T_{ab}$, $n\eta^2 T_{ab}$ and $u\,d^\top B_{ab}$ by the right side of \eqref{eq:remainder} in $L^2$. Using \eqref{eq:anc} on two pairs gives
\begin{equation}
 \|\operatorname{av} w_{ab}R_{ab}\|_2\le C n^{3/2}\eta^2(1+1/(n\eta)).
 \label{eq:rescost}
\end{equation}

For two candidates, $\|\E_0[A_{ab} A_{a'b'}^\top\mid y]\|\le Cn^2\mathcal P(y)$. When all four anchors differ, each first derivative with respect to their \emph{values} obeys the same bound. To verify this, hold the conditional Gaussian residual fixed and differentiate the regression mean. For any one anchor the sum of the absolute values of these derivatives over the window is bounded, by geometric regression and the bounded inverse anchor covariance. The derivatives of $T,B,C$ then have conditional $L^{p'}$ norm at most $C_{p'}\mathcal P(y)$. For $B$ this uses spatial derivatives through order three of $V$. Product differentiation, conditional H\"older and polynomial domination at finite length justify the claimed estimate.

Multiply the conditional matrix by the four-anchor density and call it $M$. Change variables to $(Y_a,d,Y_{a'},d')$ with unit absolute Jacobian. In $d^\top M(d,d')d'$ the term with $M(0,d')$ integrates to zero over the first centered ball. The derivative bound times the Gaussian envelope gives
\[
 |\E_0[w w' d^\top A_{ab} A_{a'b'}^\top d']|\le C n^2\eta^3 .
\]
The other free endpoints have an integrable Gaussian envelope and both ball volumes cancel the weight denominators. With one shared anchor use $Cn^2\eta^2$ without cancellation, and for identical pairs use $Cn^2$. Multiplying by the fractions of these pairs and taking a square root yields
\begin{equation}
 \|\operatorname{av} w_{ab}d_{ab}^\top A_{ab}\|_2
 \le C(n\eta^{3/2}+\sqrt n\,\eta+1).
 \label{eq:lincost}
\end{equation}
Cancellation is applied to the conditional moment and density, never to the receiver's test. Projecting, using contraction and setting $\eta=n^{-2/3}$ in \eqref{eq:wcost}, \eqref{eq:rescost} and \eqref{eq:lincost}, gives
$\|\E_0[\operatorname{av}T_{ab}\mid\G_m]\|_2\le C n^{1/6}$.

\paragraph{Covering the path.}
For every dyadic $n=2^j\le m/4$ take the left window $[n,n+\lfloor n/4\rfloor]$ of integer times and its reflection about $m/2$. Add singleton windows $\{0\},\{m\}$ and order them from left to right. Choose one point uniformly and independently in each window. The scores between successive points sum to the full score on every path. Averaging these choices gives exactly the averages just bounded. Adjacent windows use the smaller scale, with scale one at the ends. The two central windows have scale $n$ satisfying $4n\le m<8n$. Sizes and cross-distances obey the required fixed comparisons. The triangle inequality and $\sum_{2^j\le m}2^{j/6}=O(m^{1/6})$ finish the proof. For $m<4$ use a constant bound.
\end{proof}

\section{From the score to a likelihood bound at nonzero amplitude}
\label{app:lik}

For an interval $I=[a,b]$ let $\G_I$ include its labeled endpoints and its bag of $b-a$ increments. Set
\[
 L_I=\E_0\left[\prod_{i=a}^{b-1} l_t(Y_i,Y_{i+1})\ \middle|\ \G_I\right],
 \qquad D_I^*=L_I-1 .
\]
Here $L_I$ is a likelihood ratio changing only the transitions and keeping the initial law fixed. The full ratio on this record is $\psi_t(Y_a)L_I$. These quantities are distinct from the prediction loss and the increments. Write $L_{[0,k]}$ for a segment of length $k$ and set
\[
 A_k=\norm{D_{[0,k]}^*}_{2,0},\quad
 h_k(y)=\E_0[(D_{[0,k]}^*)^2\mid Y_0=y],\quad
 W_0(y)=(1+\norm y^2)^q,\qquad q\ge\max(p,1)
\]
for a fixed integer $q$ and the polynomial exponent in \eqref{eq:lt}.

\begin{lemma}[Endpoint control]\label{lem:endpoint}
For all $k\ge1$ and sufficiently small $t$,
\begin{align}
 h_k(y)&\le C W_0(y)\big(t^2+\max_{0\le l<k} A_l^2\big),\label{eq:drift}\\
 \E_0[(D_{[0,k]}^*)^2\mid Y_k=y]&\le C h_k(y)+Ct^2 W_0(y).\label{eq:reverse}
\end{align}
\end{lemma}
\begin{proof}
The ratio $L_{[0,k]}$ has conditional mean one given the starting point. Revealing the first edge and the remaining segment record generates the original record. The finer ratio is $l_t(Y_0,Y_1)L_{[1,k]}$. Conditional Jensen and the starting-point property give
\[
 h_k(y)\le b(y)+\int p_0(y,z)l_t(y,z)^2 h_{k-1}(z)\dd z .
\]
We have $h_0=0$, $h_1=b\le C_b t^2 W_0$ by \eqref{eq:single} and $(1+\norm y)^2\le2(1+\norm y^2)$. On any fixed ball $\norm y\le R_*$, $p_0(y,z)l_t(y,z)^2\le C_{R_*}\varphi(z)$. Indeed the log of $p_0(y,z)/\varphi(z)$ has a strictly negative quadratic part in $z$ since $s>0$, and \eqref{eq:log} adds at most linear growth.

For the exterior write $z=\Lambda y+\zeta$ with $\zeta\sim\N(0,I-\Lambda^2)$. Then
\[
 \frac{\int p_0(y,z)l_t(y,z)^2 W_0(z)\dd z}{W_0(y)}
 \le\E\left[e^{2C\eta_t(1+\norm\zeta)}
 \left(\frac{1+(r\norm y+\norm\zeta)^2}{1+\norm y^2}\right)^q\right].
\]
Choose $\eta_0>0$ small with $r^{2q}\E e^{2C\eta_0(1+\norm\zeta)}<1$. Replacing $\eta_t$ by $\eta_0$ for small $t$, the integrand is bounded by $e^{2C\eta_0(1+\norm\zeta)}(2+2\norm\zeta^2)^q$. Dominated convergence as $\norm y\to\infty$ gives a fixed $R_*$ and a contraction factor $\theta<1$ on the exterior, independent of the expanding cutoff. Induction proves \eqref{eq:drift} using the interior bound $C_{R_*}(t^2+A_{k-1}^2)$ and choosing the induction constant at least $C_b/(1-\theta)$.

Reversibility and the two visible endpoints give
$L_{[0,k]}=\psi_t(Y_k)L_{[0,k]}^{\leftarrow}/\psi_t(Y_0)$, where the reverse record swaps the endpoints and negates the increments. The ratio of marginal factors is bounded, and its difference from one is bounded by $Ct((1+\norm{Y_k})^p+(1+\norm{Y_0})^p)$ by \eqref{eq:lt}. Given $Y_k=y$ the initial value under the null is Gaussian with mean $\Lambda^k y$ and covariance at most $I$. This proves \eqref{eq:reverse}. No mean-one assertion conditional on the final endpoint is used.
\end{proof}

\begin{lemma}[Unordered likelihood]\label{lem:lik}
There are $c,C>0$ such that $t^2\sqrt m\le c$ implies $A_m\le C a_m$ and \eqref{eq:lik}. The full-ratio bound also holds when one deterministic cut and both subinterval records are revealed.
\end{lemma}
\begin{proof}
Split $I$ at its midpoint into $J,K$ with lengths differing by at most one. The two records determine the parent record. By conditional independence given the midpoint and factorization of the transition ratio,
\begin{equation}
 D_I^*=\E_0[D_J^*+D_K^*+D_J^*D_K^*\mid\G_I].
 \label{eq:recur}
\end{equation}
For any interior random variable $X$ of an interval $I$ inside the root and either path law,
\begin{equation}
 \E_z[X\mid\G_m]=\E_z[\E_z[X\mid\G_I]\mid\G_m],\qquad z=0,t .
 \label{eq:notnested}
\end{equation}
Although the two records need not be nested, the record of $I$ together with the complete exterior determines $\G_m$. Given its two endpoints the interior is independent of the exterior. Conditioning first on this finer information proves the equality. It also holds for marks generated with fresh coins.

Expand only the two linear terms in \eqref{eq:recur} recursively, using \eqref{eq:notnested}. Single-edge records reveal both endpoints. This gives the identity
\begin{equation}
 D_{[0,m]}^*=\E_0\left[
 t S^f_{0:m}+
 \sum_{i<m}(l_t(Y_i,Y_{i+1})-1-t s_f(Y_i,Y_{i+1}))+
 \sum_{I\ {\rm internal}}D_{J(I)}^*D_{K(I)}^*
 \ \middle|\ \G_m\right].
 \label{eq:exact}
\end{equation}
The first projection costs $Ct m^{1/6}$ by Lemma~\ref{lem:score}. The second sum consists of martingale differences of norm at most $Ct^2$ by \eqref{eq:single}, so costs $Ct^2\sqrt m$.

Each product in the last sum has mean zero given the past through the interval start, by conditioning through its midpoint. Products within a level are therefore orthogonal, including intervals that touch. For child lengths $j,k$, conditional independence and Lemma~\ref{lem:endpoint} give
\begin{equation}
 \norm{D_J^* D_K^*}_{2,0}^2
 \le C\int (h_j(y)+t^2 W_0(y))h_k(y)\varphi(y)\dd y
 \le C\big(t^2+\max_{l<\max(j,k)} A_l^2\big)^2 ,
 \label{eq:prod}
\end{equation}
since $W_0$ is square integrable under $\varphi$.

Assume inductively $A_l\le U t l^{1/6}+V_*t^2\sqrt l$ for $l<m$. At depth $d$ put $u=m/2^d$. A level with a split has $u>1$. Each child has length at most $\lceil\lceil u\rceil/2\rceil\le u$. The norm of this level is bounded by
$C2^{d/2}(t^2+U^2t^2 u^{1/3}+V_*^2t^4 u)$.
Summing over levels uses $\sum_d u^{-1/6}\le C$ and $\sum_d\sqrt u\le C\sqrt m$. Thus
\[
 A_m\le C_1 t m^{1/6}+C_2(1+U^2)t^2\sqrt m+C_3 V_*^2t^4 m .
\]
First choose $U\ge C_1$, then $V_*\ge2C_2(1+U^2)$ and finally $c\le1/(2C_3 V_*)$. Enlarge the constants for the length-one base case. The assumption $t^2\sqrt m\le c$ passes to all shorter intervals, closing the induction. The initial factor costs at most $2A_m+\norm{\psi_t-1}_{2,0}$ for the full deviation. For any one cut, the same \eqref{eq:prod} and the two child bounds apply to $\psi_t(Y_0)(1+D_J^*)(1+D_K^*)$. Their product term is $O(a_m^2)$ and $a_m$ is bounded in this regime. This proves both claims.
\end{proof}

\section{Conditional count moments and low frequencies}
\label{app:mom}

We now allow the marking kernel to depend on $(m,\eps)$. Condition on public randomness and fix an arbitrary sequence of kernels with a common finite alphabet bound $J$. The same kernel is used for every edge on a path. In this appendix encode any subset of the labels by unit coordinate vectors and all remaining labels by zero, writing $A_i$ for the vector. The constants are uniform in the kernel. We assume $m\to\infty$, $t^2\sqrt m\to0$, so $a_m=t m^{1/6}+t^2\sqrt m\to0$. For a unit vector $u$ and interval $I$ of $k$ edges put
\[
 X_I=\sum_{i\in I}u^\top(A_i-\mu_0),\quad \mu_0=\E_0 A_i,\qquad
 M_I^z=\E_z[X_I\mid\G_I],\quad N_I^z=\E_z[X_I^2\mid\G_I],\qquad z=0,t ,
\]
where sums on intervals use the starting indices of their edges. The finite path laws are equivalent, so functions of the record may be compared under either law.

\begin{lemma}\label{lem:cond}
Uniformly for $k\le m$,
\begin{equation}
 \norm{M_I^t-M_I^0}_{2,t}\le C\sqrt k\, a_k^{1/3},\qquad
 \norm{N_I^t-N_I^0}_{1,t}\le Ck\, a_k^{1/3}.
 \label{eq:mom}
\end{equation}
\end{lemma}
\begin{proof}
First $\norm{X_I}_{8,z}\le C\sqrt k$. For a bounded, centered local function let $B_j$ sum the absolute product expectations over nondecreasing $j$-tuples of edge indices. Split at a largest gap $d$. The difference from the product of the two expectations is at most $C_j r^{(d-1)_+}$ by the interval covariance bound, using a constant for repetitions. The total error is at most $C_j k\sum_{d\ge0}(d+1)^{j-1}r^{(d-1)_+}$. The remaining sum is bounded by $\sum_{i=1}^{j-1}B_iB_{j-i}$. From $B_1=0$, induction gives $B_j\le C_j k^{\lfloor j/2\rfloor}$ for $2\le j\le8$. By \eqref{eq:pdrift} the mean shift of the sum under $P_t$ is $O(kt^2)\le C\sqrt k$, proving the assertion.

Split $I$ into two children $J_1,J_2$. For $F$ measurable in both child records together, set
$\Delta_I(F)=\E_t[F\mid\G_I]-\E_0[F\mid\G_I]$.
If $R$ is their joint likelihood ratio, then
\begin{align}
 \norm{\Delta_I(F)}_{1,t}
 &\le \E_0|(R-1)(F-\E_0[F\mid\G_I])|
 \le C a_k\norm F_{2,0},\notag\\
 \norm{\Delta_I(F)}_{2,t}&\le C a_k^{1/3}\norm F_{8,0} .
 \label{eq:replace}
\end{align}
For the first line the denominator $\E_0[R\mid\G_I]$ from the conditional law cancels when integrating under $P_t$. Apply Lemma~\ref{lem:lik}. The $L^4(P_t)$ norm is at most $C\norm F_{8,0}$ by conditional contraction, Cauchy--Schwarz and $\norm R_{2,0}\le C$. Interpolating gives the second line.

Given the two child records their interiors and marks are independent. With $\Delta M_I=M_I^t-M_I^0$ we have
\[
 \Delta M_I=\E_t[\Delta M_{J_1}+\Delta M_{J_2}\mid\G_I]+e_I,\qquad
 e_I=\Delta_I(M_{J_1}^0+M_{J_2}^0),\qquad
 \norm{e_I}_{2,t}\le C\sqrt k\,a_k^{1/3}.
\]
At leaves both endpoints are given, so the mark kernel is unchanged and the difference is zero. Use \eqref{eq:notnested} to expand recursively to the projection of the sum of the internal errors. Center each error under $P_t$. By \eqref{eq:row} the centered sum at depth $l$ has norm at most $C\sqrt k\,a_{\lceil k/2^l\rceil}^{1/3}$. These bounds sum to at most $C\sqrt k\,a_k^{1/3}$ by geometric decay. Pay the mean only at the root. It is
$\E_t X_I-\E_t M_I^0=O(kt^2+\sqrt k\,a_k)$
by \eqref{eq:pdrift} and the root likelihood bound, since $\E_0 M_I^0=0$. This proves the first estimate.

For the second moment the recursion has the same two linear child terms, a cross term
$2\E_t[M_{J_1}^t M_{J_2}^t-M_{J_1}^0 M_{J_2}^0\mid\G_I]$
and the error
$\Delta_I(N_{J_1}^0+N_{J_2}^0+2M_{J_1}^0 M_{J_2}^0)$.
The first-moment result and Cauchy--Schwarz bound the cross term in $L^1(P_t)$ by $C k a_k^{1/3}$, using $\norm{M_{J_i}^0}_{2,t}\le C\sqrt k$ by change of measure. The error costs $Cka_k$ by \eqref{eq:replace}. The leaves again have zero difference. At each depth sum the bounds by interval length and then sum the resulting geometric series. This proves \eqref{eq:mom}.
\end{proof}

\paragraph{Low frequencies with the entire record retained.}
Let $F=\sum_i A_i$ and define finite complex measures on the record space by
\[
 \nu_z(\theta)(B)=\E_z[\ind_{\{\G_m\in B\}}\exp(\ii\theta^\top(F-m\mu_0))],\qquad z=0,t .
\]
For complex measures let $\norm\cdot_{\rm var}$ denote the supremum of integrals in absolute value against complex functions of modulus at most one. For a difference of probability measures this is twice our TV distance. For each fixed vector $x$,
\begin{equation}
         \norm{\nu_t(x/\sqrt m)-\nu_0(x/\sqrt m)}_{\rm var}\longrightarrow0 .
 \label{eq:low}
\end{equation}
To prove it, reveal records of $b$ consecutive segments with lengths differing by at most one, for a fixed integer $b$. The TV distance between the laws of these records is $O(t+b a_m)$. Start with the first marginal, then replace successive segment kernels in order. In a hybrid with a true prefix the next start is stationary under $P_t$, with density ratio at most two. The integrated conditional TV of a length $k$ segment given its start is thus bounded by $C A_k$ using the fixed-start ratio under the null. This argument uses a fixed number of segments.

Given these records, segment contributions are conditionally independent. For $x\ne0$ take $u=x/\norm x$. Compare the products of the segment characteristic functions by telescoping. Expand each factor to second order and average its difference in absolute value over the $P_t$ records. By \eqref{eq:mom} it is at most
\[
 C\left(\norm x\sqrt{k/m}\,a_k^{1/3}+\norm x^2(k/m)a_k^{1/3}
               +\norm x^3(k/m)^{3/2}\right).
\]
For the remainder on the null side use the sixth moment and the record likelihood in $L^2(P_0)$ to control its conditional third absolute moment averaged under $P_t$. The perturbed remainder follows directly from the moment bound. The comparison is uniform over tests of the records bounded by one. After forgetting the segmentation, first send $m\to\infty$ then $b\to\infty$, as the remaining bound is $C\norm x^3/\sqrt b$. At $x=0$ Lemma~\ref{lem:lik} suffices. This proves \eqref{eq:low}.

\section{Uniform lattice smoothing for common symbols}
\label{app:lat}

Pass to a subsequence on which each null category probability converges. Call the categories with a positive limit common and the others rare. Use one common category as reference. Let $F$ count the other $d$ common categories, coding all rare categories as zero for this vector, and let $R$ be the vector of rare counts. The constant $b>0$ below is a lower bound for the common null probabilities on this subsequence. We deliberately allow the kernels, including the shapes of the common bins, to change. When $d=0$ the conclusions for $F$ follow from Lemma~\ref{lem:lik} alone.

\subsection{A uniform two-edge inequality}

For a two-edge segment let $G_2$ be its endpoint and unordered increment record, and let $F_2,R_2$ be its two count vectors. For $d\ge1$ we claim
\begin{equation}
 \E_0\left[1-\left|\E_0(e^{\ii\theta^\top F_2}\mid G_2)\right|^2\right]
     \ge c\|\theta\|^2,\qquad \theta\in[-\pi,\pi]^d ,
 \label{eq:phase}
\end{equation}
where $c>0$ depends only on $b,d$ and the spectrum.

Suppose instead that the left side is $o(\ell^2)$ along a sequence with $\ell=\norm\theta>0$. An individual phase $X$ takes values $1,e^{\ii\theta_1},\ldots,e^{\ii\theta_d}$. Define $f(y)=\E[X\mid S=y]$, $g(y)=f(y)/|f(y)|$ where nonzero, and $g=1$ elsewhere. Given the three frames the two private draws are independent. By conditioning on these frames the left side bounds $\E_0[1-|f(S)|^2]$ from above. Consequently $\E_0|X-g(S)|^2\le2\E_0(1-|f(S)|^2)=o(\ell^2)$, and $|g-1|\le2\ell$ since $|f-1|\le\ell$.

Write the three frames as $a,b',c'$ and put $A=a+b', B=b'+c', D=a+c'-2b'$. The product $g(A)g(B)$ is within squared error $o(\ell^2)$ of a function of $G_2$, by the assumption and the preceding single-phase estimate. Swapping the two changes replaces $b'$ by $a+c'-b'$, hence $(A,B)$ by $(A+D,B+D)$, preserving $G_2$. On each fixed compact box the Gaussian density is bounded below. The swap is an invertible linear transformation, and the map from $(a,b',c')$ to $(A,B,D)$ has absolute determinant $4^2=16$. With $h_D(y)=g(y+D)/g(y)$, it follows that on every fixed bounded box
\begin{equation}
 \int |h_D(A)h_D(B)-1|^2\dd A\dd B\dd D=o(\ell^2).
 \label{eq:dh}
\end{equation}
Substituting $B=A+D$ into this integral estimate would be invalid. Instead use another free vector $C$ and
\[
 |h_D(A)h_D(A+D)-1|
 \le |h_D(A)h_D(C)-1|+|h_D(A+D)h_D(B)-1|+|h_D(C)h_D(B)-1|.
\]
Each term has squared integral $o(\ell^2)$ on boxes of $(A,B,C,D)$ by \eqref{eq:dh} and a full-rank change of variables. Integrate out the extra variables to get $\int |g(A+2D)-g(A)|^2\dd A\dd D=o(\ell^2)$ on bounded boxes. Changing to two free coordinates and using $|g-1|\le2\ell$ on the Gaussian tails gives $\E|X-X'|^2=o(\ell^2)$ for independent copies. But the pairs including the reference symbol alone contribute at least
$2b^2\sum_j|1-e^{\ii\theta_j}|^2\ge8b^2\ell^2/\pi^2$.
This proves \eqref{eq:phase}.

The same inequality, with a possibly halved constant, holds under $P_t$ and when the conditioning is augmented with $R_2$ under either law. Indeed for $p_v$ the conditional probabilities of $F_2=v$, the expectation on the left is
\begin{equation}
             \sum_{v,w}\E[p_v p_w](1-\cos(\theta^\top(v-w))).
 \label{eq:cos}
\end{equation}
There are boundedly many coefficients. The full three-frame laws converge in TV and the marking kernel is identical under the two laws at each $m$. For any label, the expected absolute difference of its conditional probabilities, integrated under the true record distribution, is bounded by twice the variation norm of the joint difference, by adding and subtracting the null conditional probability times the true record law. Thus the coefficients change by $o(1)$. Also, revealing $R_2$ changes a conditional probability by at most $2\PP(R_2\ne0)$ in $L^1$, by separating the common atom $R_2=0$. Every cosine factor is $O(\ell^2)$, proving the uniform assertion including frequencies approaching zero.

\subsection{Conditional smoothing and inversion}

Partition a path, or a segment with length comparable to $m$, into pairs of successive edges, leaving at most one singleton. Give the record of each such piece and optionally the rare counts of each piece. Denote this finer information by $\mathcal D$. Given it, the pieces are independent by the Markov property, since each shared endpoint is known. For each coefficient in \eqref{eq:cos}, the empirical average of $p_vp_w$ over the two-edge records concentrates about its expectation by \eqref{eq:row}, uniformly for our sequence of kernels. The variables are bounded, and the number of coefficients is fixed. Let $E_z$ be the event in $\mathcal D$ that the maximum absolute difference between these averages and their current expectations is at most $m^{-1/4}$. By Chebyshev and a union bound $P_z(E_z^c)=O_J(m^{-1/2})$. On $E_z$ these additive errors are small enough that the empirical analogue of \eqref{eq:phase} retains a fixed positive constant simultaneously for every $\theta$. This uses the $O(\ell^2)$ bound for each factor. Since $\sqrt{1-u}\le e^{-u/2}$, multiplication of conditional characteristic functions on this event gives
\begin{equation}
 \left|\E_z[e^{\ii\theta^\top F_{\rm seg}}\mid\mathcal D]\right|
              \le e^{-c' m\norm\theta^2},\qquad \theta\in[-\pi,\pi]^d .
 \label{eq:smooth}
\end{equation}
A singleton costs only a factor of modulus at most one. We need no local limit theorem for the unconditioned sum. In particular the record here is much finer than the usual endpoint conditioning in Markov local limit theory \citep{sarig}.

First apply this to the full path with no revelation of rare counts. In $\nu_z$ from \eqref{eq:low} restrict separately to $E_z$ to form $\widetilde\nu_z$. Each new measure differs from its original by at most $P_z(E_z^c)$ in variation norm. The original and restricted functions of frequency are continuous in variation norm, since the count is bounded at each fixed $m$. By \eqref{eq:low} the restricted difference at $x/\sqrt m$ still tends to zero for each fixed $x$. The record $\G_m$ is a function of $\mathcal D$. After rescaling $x=\sqrt m\,\theta$, \eqref{eq:smooth} bounds the integrand by $2e^{-c'\norm x^2}$. Thus
\[
 \int_{[-\pi,\pi]^d}\norm{\widetilde\nu_t(\theta)-\widetilde\nu_0(\theta)}_{\rm var}\dd\theta
                 =o(m^{-d/2}).
\]
Fourier inversion at each integer count yields the same order for the difference of restricted record measures, uniformly over counts. To see the uniformity, test by any bounded function of the record of modulus at most one, move the absolute value inside the integral and only then take the supremum. The centering phase has modulus one. The ball $\norm{F-m\mu_0}\le L\sqrt m$ contains $O_L(m^{d/2})$ lattice points. Outside it the two tails total $O(1/L^2)$ by the moment estimates. Restore the discarded events just once and let $L\to\infty$. We have proved
\begin{equation}
      \TV(\mathcal L_t(\G_m,F),\mathcal L_0(\G_m,F))\longrightarrow0.
 \label{eq:common}
\end{equation}

Second, for either mode of the finer information and any $\eta_m\ge0$ tending to zero,
\begin{equation}
 \E_z\sup_{\substack{h\in\mathbb Z^d\\\norm h\le\eta_m\sqrt m}}
 \TV(\mathcal L_z(F_{\rm seg}\mid\mathcal D),
       \mathcal L_z(F_{\rm seg}+h\mid\mathcal D))\longrightarrow0 .
 \label{eq:shift}
\end{equation}
Indeed \eqref{eq:smooth} and $|1-e^{\ii\theta^\top h}|\le\norm\theta\norm h$ yield an $O(\eta_m m^{-d/2})$ bound per lattice point on $E_z$. By conditional independence the trace of the conditional covariance is $O(m)$. Sum the pointwise bound on a ball of radius $L\sqrt m$ around the conditional mean and bound the outside by $O((L-\eta_m)^{-2})$. Take limits in the same order as above. Conditional mixing of probability laws and convexity of TV give \eqref{eq:shift} for any coarsening of $\mathcal D$ as well. In particular it holds for records of even-sized blocks and optionally their separate rare counts, with the segment endpoints taken at block boundaries.

\section{Rare symbols and collisions of reordered paths}
\label{app:rare}

A zero-probability class under $P_0$ also has zero probability under $P_t$ by absolute continuity. On a further subsequence assume every rare category with probability $p=p_0\to0$ satisfies either $mp\to0$ or $mp\ge c>0$. In the first case $mp_t\to0$ as well by \eqref{eq:pdrift}. Merge it into the reference category, with probability $o(1)$ of changing any observed count when the omitted entries are restored as zeros. For the remaining rare categories $t^4=o(p)$ and $p_t/p\to1$. The next argument applies even when $mp$ stays bounded away from both zero and infinity.

\begin{lemma}[Predictability of a rare count]\label{lem:rare}
For a remaining rare category, let $N$ denote its count on $k$ edges. Then \eqref{eq:rare} holds under $P_0$ and $P_t$, using its null probability $p$ in the denominator. For fixed $k$, the probability of hits at two distinct edges for any two categories of null probabilities at most $p$ is $o(p)$ under either law.
\end{lemma}
\begin{proof}
We first work under $P_0$. Write $b(u)$ for the probability of the chosen category given the sum $u$. Thus $0\le b\le1$ and $\int b\phi_V=p$ where $\phi_V$ is the density of $\N(0,V)$, $V=2(I+\Lambda)$.

\paragraph{The two orders.}
Given $\G_k$, possible paths are determined by the first vertex and a permutation of the increments. Ties have probability zero. The map to the first vertex and ordered increments has unit absolute Jacobian. Sorting the increments measurably thus shows that the conditional probability of each path is proportional to its Gaussian path density $f$. Write $T_\pi$ for the linear map reordering the increments by $\pi$, fixing the first vertex and hence also the last. By taking two independent orders given the same record, the numerator in \eqref{eq:rare} is a sum, over $i,j<k$ and permutations $\pi$, of terms
\begin{equation}
 \int b(S_i(y))b(S_j(T_\pi y))
       \frac{f(y)f(T_\pi y)}{\sum_\tau f(T_\tau y)}\dd y .
 \label{eq:perm}
\end{equation}
The first order here is integrated in its original unconditional law.

\paragraph{Distinct linear forms.}
Let $U=S_i(y)$ and $U'=S_j(T_\pi y)$. If these linear forms differ, the term is $o(p)$ for fixed $k$. To prove this, bound the fraction by $\sqrt{f(y)f(T_\pi y)}$. With $P$ the precision of the segment, the quadratic form
\begin{equation}
 y^\top P y+(T_\pi y)^\top P(T_\pi y)-U^\top V^{-1}U-(U')^\top V^{-1}U'
 \label{eq:pd}
\end{equation}
is positive definite. The path energy minus the marginal energy of its sum is nonnegative, with equality precisely at the Gaussian conditional mean path. In a coordinate of correlation $\rho$, the conditional mean has height $U/2$ at sites $i,i+1$ and falls by a factor $\rho$ per step on either side, using scalar notation. If both energies attained equality on a nonzero path, the two fixed endpoints in a nonzero coordinate would give
$\rho^i U=\rho^j U'$ and $\rho^{k-1-i}U=\rho^{k-1-j}U'$.
Thus $i=j$ and $U=U'$ in that coordinate. The signed increments of its conditional mean are all distinct, with one zero and two geometric sequences of opposite signs. Hence $\pi$ must be the identity, contradicting distinct forms. This proves the assertion without any uniform-in-$k$ eigenvalue gap.

Both forms have coefficient $2I$ on the initial value in increment coordinates. Different scalar coefficient lists on the increments give joint full rank. Integrating out the remaining variables using \eqref{eq:pd}, the dominating density on $(u,u')$ is at most
\[
 C_{k,\pi}\sqrt{\phi_V(u)\phi_V(u')}\exp(-c_{k,\pi}(\norm u^2+\norm{u'}^2)).
\]
For every $c>0$, $\int b\sqrt{\phi_V}e^{-c\norm u^2}\dd u=o(\sqrt p)$. On a fixed ball it is at most a constant times $p$, and on its complement Cauchy--Schwarz gives $\sqrt p$ times a tail factor as small as desired. This proves the $o(p)$ claim. For $\pi=\id$, $i\ne j$, the same upper bound uses $f(y)$ itself and permits two different functions of means at most $p$. This proves the two-hit assertion under $P_0$.

\paragraph{Identical linear forms.}
For a given record label each distinct increment. Since
\[
 S_i=2Y_0-2\sum_{h<i}D_h-D_i ,
\]
two forms coincide exactly when both orders have the same position $i$, target label there, and set of preceding labels. For fixed $i$ partition the orders into these classes. The value of $S_i$ is constant within a class. Suppose a good subset of one class admits transformations such that the images over all good orders and all their chosen transformations are disjoint and the sum of image densities for each good order is at least $B_0$ times its own density. The conditional mass of the good subset of this class is at most $1/B_0$, by summing all image densities and dividing by the total over orders. Disjointness is needed only within each class.

\emph{Large sums.} Fix $M$ large and consider $\norm{S_i}>M$ with $k\ge2$. Swap edge $i$ with the next one, or the preceding one at the last edge. This is injective. For the three involved frames $a,b',c'$ the log ratio of the transformed to original path density is
\[
              -(a+c')^\top W(a+c'-2b'),\qquad W=(I-\Lambda)[2(I+\Lambda)]^{-1}
\]
by the reversal formula. Given the first sum $u$, the conditional means are $u/2,u/2,\Lambda u/2$, reflected if conditioning on the second sum. At these means the log ratio equals $u^\top(I-\Lambda)^2u/8$. The residual linear term has standard deviation $O(\norm u)$ and the pure residual quadratic term has bounded first absolute moment. Thus uniformly in $\norm u>M$ the density gain is at least $\exp(c M^2)$ except on a conditional event of probability $O(M^{-2})$.

\emph{Bounded sums.} Suppose $\norm{S_i}\le M$ and $2n\le i$, $i+2n\le k$, where $n\ge3$. Choose integer $a\in[i-2n,i-n]$ and $b'\in[i+n,i+2n]$ and reverse the increments on $[a,b')$. Within one class color the preceding labels P, the target E and the remaining labels Q. The resulting color string is
\begin{equation}
             \mathrm P^{a}\mathrm Q^{b'-i-1}\mathrm E\mathrm P^{i-a}\mathrm Q^{k-b'}.
 \label{eq:color}
\end{equation}
Both inner runs are nonempty, as in Figure~\ref{fig:reverse}. The initial run and the position of E recover $a,b'$, then the inverse reversal recovers the original order. This proves the required disjointness.

Conditional on $S_i=u$ in the ball, let $H_n$ count anchor pairs with $\norm{d}\le n^{-1/2}$, $d=Y_a+Y_{b'}$. We have $\E[H_n\mid u]\asymp_M n$ and $\var(H_n\mid u)\le C_M n$. Here are details of uniformity. Each success probability lies between $c_M/n$ and $C_M/n$. The conditional mean of $d$ is $(\Lambda^{i-a}+\Lambda^{b'-i-1})u/2$, of norm at most $r^{n-1}M$. A lower constant independent of $M$ at fixed $n$ would fail. For four distinct anchors the conditional covariance of their two success indicators is bounded in absolute value by
\[
 C_M n^{-2}(r^{|a-a'|}+r^{|b'-b''|}+r^{n-1}),
\]
where the other pair is $(a',b'')$. Indeed conditioning on $S_i$ changes the anchor covariance by $O(r^{2(n-1)})$. The joint covariance of the anchors and $S_i$ has uniform spectral bounds by disjoint coordinate supports and the path bounds. Its conditional covariance inherits such bounds. Interpolate the off-diagonal block between the two pairs to zero, keeping the conditional means fixed. This is a convex combination with the block diagonal covariance and retains both spectral bounds. Differentiating the joint density gives the off-diagonal norm times a Gaussian envelope, and integrating both balls costs $O(n^{-2})$, as in \eqref{eq:anc}. With one shared anchor the joint success probability is $O_M(n^{-2})$. Identical pairs cost $O_M(1/n)$. Summation proves the variance bound. Except with conditional probability $O_M(1/n)$, there are at least $c_M n$ successes, with a smaller $c_M$.

Also require $\norm{\sum_{h=a}^{b'-1}(Y_h+Y_{h+1})}\le L\sqrt n$ for a fixed $L$. Given $S_i=u$ and $d$ in the respective balls, the conditional second moment of this sum is $O_M(n)$. Conditioning reduces its covariance, originally controlled by the row sum. Geometric summability controls the covariances with $S_i,d$. Their stacked covariance is at least $2(1-r)I_4/(1+r)$ by the disjoint vertex supports, giving the conditional mean bound. Therefore the expected number of lost successes is at most $C_M n/L^2$. By Markov's inequality, except with conditional probability $O_M(n^{-1}+L^{-2})$, at least $c_M n/2$ images remain. Each of their log density ratios is at least $-C(L+1)$ by the reversal formula. The conditional mass of good orders in any one such class is thus at most $C_M e^{C(L+1)}/n$.

\paragraph{Summing the collision terms.}
For the two conditional orders, bound the contribution when either order fails its good condition by twice the corresponding one-order error weighted by $b(S_i)^2$. This uses equality of $S_i$ on the class and exchangeability of the two orders. Since $b^2\le b$, the conditional failure bounds given $S_i$ cost at most $p$ times their uniform bounds. When both are good, apply the class mass bound to the second order and integrate the first. Thus for each interior $i$ the total same-form contribution is at most
\[
 Cp\left(M^{-2}+e^{-cM^2}+C_M(n^{-1}+L^{-2})+C_M e^{C(L+1)}/n\right).
\]
The at most $4n+2$ boundary positions cost at most $p$ each. Take $n=\lfloor\sqrt k\rfloor$ for large $k$. With $M,L$ fixed take $m\to\infty$ first to eliminate the finitely many distinct-form terms at each $k$, then $k\to\infty$, then $L\to\infty$ and $M\to\infty$. This proves \eqref{eq:rare} at the null.

\paragraph{Transfer to the alternative.}
For fixed $k$ the numerator under either law equals
$\sup_{0\le f(\G_k)\le k}\E_z[2 f N-f^2]$.
Use the fixed-length relative density bound following \eqref{eq:single} on the nonnegative terms separately. The exceptional set costs $O(k^2)o(t^4)=o(p)$ for each fixed $k$. Thus the numerator under $P_t$ is at most $(1+o(1))^2/(1-o(1))$ times its null value plus $o(p)$, by rescaling the test function to $(1-\eta)f/(1+\eta)\in[0,k]$ when the ratio is within $\eta=o(1)$ of one on the retained event. The two-hit assertion transfers by the same truncation. This finishes the lemma.
\end{proof}

\section{Removing rare counts without losing the common counts}
\label{app:pois}

\subsection{Conditional Poisson approximation}
Fix an even integer $k$. Divide the path into consecutive blocks of $k$ edges and an optional shorter tail. Let $\mathcal H_k$ be the collection of the separate endpoint and increment records, which determines $\G_m$. Given $\mathcal H_k$, the block interiors and their private coins are independent. With $p_j$ denoting the null probability of a remaining rare category, set $\Pi_m=\bigotimes_{j\ {\rm rare}}\operatorname{Pois}(mp_j)$. We prove for $z=0,t$ that
\begin{equation}
 \lim_{\substack{k\to\infty\\k\ {\rm even}}}\limsup_{m\to\infty}
 \TV\big(\mathcal L_z(\mathcal H_k,R),\,\mathcal L_z(\mathcal H_k)\otimes\Pi_m\big)=0 .
 \label{eq:pr}
\end{equation}
Process the rare categories in decreasing order of null probability, fixing the order on a subsequence. For the current category of probability $p$, write $N$ for its count in a block, $B$ for the vector of the still smaller, unprocessed counts there, and $G$ for the block record. The second moment of $M=\E_z[N\mid G,B]$ satisfies
\begin{equation}
 \lim_{k\to\infty}\limsup_{m\to\infty}\E_z M^2/(kp)=0
 \label{eq:reveal}
\end{equation}
for full blocks. To verify it, on $B\ne0$ apply Jensen and use $k^2 P_z(N>0,B\ne0)=o(p)$ at fixed $k$ by Lemma~\ref{lem:rare}. On $B=0$ with $P_z(B=0\mid G)\ge1/2$ the integrated contribution is at most $2\E_z(\E_z[N\mid G])^2$. On the remaining event $E=\{B=0,P_z(B=0\mid G)<1/2\}$ use $N=\ind_{\{N>0\}}+(N-1)_+$. The contribution is at most
\[
 2P_z(E)+2k^2 P_z(N\ge2)
 \le 4\E_z[(\E_z[\norm B_1\mid G])^2]+o(p).
\]
Indeed $2P_z(E)\le P_z(P_z(B=0\mid G)<1/2)$, and on the latter event $\E_z[\norm B_1\mid G]>1/2$. Lemma~\ref{lem:rare} applies separately to the bounded number of remaining categories, each of probability at most $p$. Dividing by $kp$ gives \eqref{eq:reveal}. This last bound avoids a factor $k^2$ on the conditional moment of the other categories.

Condition on all $G_\ell,B_\ell$ of the blocks. The variables $N_\ell$ are conditionally independent with means $M_\ell$. Set $\lambda=\sum_\ell M_\ell$. In the double limit of \eqref{eq:pr},
\begin{equation}
 \frac{\E_z|\lambda-mp|^2}{mp}\longrightarrow0,\qquad
 \frac{\E_z\sum_\ell (M_\ell^2+N_\ell(N_\ell-1))}{mp}\longrightarrow0 .
 \label{eq:psmall}
\end{equation}
For the variance of $\lambda$ use the interval bound \eqref{eq:row} under the actual law and \eqref{eq:reveal}. The squared bias divided by $mp$ is $O(mt^4)$ by \eqref{eq:pdrift}. The double-hit bound of Lemma~\ref{lem:rare} handles the factorial moments at each fixed $k$. A shorter tail costs $O_k(p)$ before dividing by $mp$.

For clarity, the conditional Stein--Chen bound \citep{chen} for the TV distance of the sum to a Poisson variable of mean $\lambda>0$ is
\begin{equation}
  \lambda^{-1}\sum_\ell\{M_\ell^2+\E_z[N_\ell(N_\ell-1)\mid G_\ell,B_\ell]\}.
 \label{eq:stein}
\end{equation}
Here is a direct verification. In $\lambda f(n+1)-nf(n)=\ind_A(n)-\pi(A)$ for the Poisson law $\pi$ let $P_n=\sum_{a\le n}\pi_a$. Then
$\lambda f(n+1)=(\sum_{a\le n}\ind_A(a)\pi_a-P_n\pi(A))/\pi_n$.
For $n\ge1$, the coefficients of $\ind_A(a)$ in $\lambda(f(n+1)-f(n))$ are nonpositive when $a\ne n$, since $(1-P_n)/\pi_n$ decreases and $P_n/\pi_n$ increases, by the termwise ratios. They sum to zero. At $a=n$ the coefficient is $1-P_n+\lambda P_{n-1}/n\le1$, using $\lambda P_{n-1}=\sum_{a\le n}a\pi_a$. Thus $\sup_{n\ge1}|\Delta f(n)|\le1/\lambda$. In both terms of the equation for the sum, subtract the contributions $M_\ell\E f(1+\sum_{b\ne\ell}N_b)$ under the conditional law. Independence and the difference bound give \eqref{eq:stein}.

Since $mp$ is bounded below, \eqref{eq:psmall} makes $P_z(\lambda<mp/2)$ vanish in the double limit. Off that event, apply \eqref{eq:stein} and
$\TV(\operatorname{Pois}(\lambda),\operatorname{Pois}(mp))\le|\sqrt\lambda-\sqrt{mp}|$, from the Poisson square-root affinity. Forget the individual $B_\ell$ while retaining their total. This removes the current category at vanishing TV cost, leaving the marginal law of the remaining categories with the records. Iterate a bounded number of times to obtain \eqref{eq:pr}.

\paragraph{Why a fixed fine partition can fail.}
It would be tempting to take $k=2$ directly in \eqref{eq:pr}. For even $m$ choose a centered ball of sums with null probability $1/(4m)$ and mark its indicator. Each two-edge record gives only four possible sums, from two edges in two orders. For scalar frames $a,b,c$ with correlation $\rho$, the reordered sums are $2a+c-b$ and $a+2c-b$. Their common variance is $6-6\rho+4\rho^2$, larger than $2+2\rho$ by $4(1-\rho)^2$. Since axes are independent, coupling with the same standard normals bounds their ball probabilities by $1/(4m)$ as well. The union bound gives probability at least $1/2$ that no possible sum on any piece hits the ball. This event is measurable in $\mathcal H_2$ and forces the actual count to be zero. An independent $\operatorname{Pois}(1/4)$ count would be positive on a fraction $1-e^{-1/4}$ of that event. Hence the TV distance at this resolution is at least $(1-e^{-1/4})/2$ for every even $m$.

\subsection{Two halves and two different resolutions of the record}
The two marginal conclusions \eqref{eq:common} and \eqref{eq:pr} do not by themselves give a joint one. Fix even $k$ and condition on $\mathcal H_k$. In each block couple $(F_\ell,R_\ell)$ to $(\widetilde F_\ell,R_\ell)$ whose two components have the product of the original conditional margins. Specifically, sample $R_\ell$ and maximally couple the corresponding conditional law of $F_\ell$ to its law given just the block record. Make the couplings independently across blocks. Then
\[
 P_z(F_\ell\ne\widetilde F_\ell\mid\mathcal H_k)
 \le2P_z(R_\ell\ne0\mid\mathcal H_k),\qquad
 \E_z[F_\ell-\widetilde F_\ell\mid\mathcal H_k]=0.
\]
The first inequality follows by separating the component $R_\ell=0$. Split at a full block boundary near the midpoint. For either half, conditional independence and centering give
\[
 \E_z\left\|\sum_{\ell\ {\rm in\ half}}(F_\ell-\widetilde F_\ell)\right\|^2
 \le C_k m\sum_{j\ {\rm rare}}p_{z,j}=o(m).
\]
This calculation precedes conditioning on the rare counts. It implies the displacement is at most $\eta_m\sqrt m$ with probability tending to one for some deterministic $\eta_m\to0$.

First replace the common counts of the left half. Given all block records, all block rare counts and the coupling on the left, the original common count on the right still has its conditional distribution given just the right block records and right rare counts. Use \eqref{eq:shift} for the right half to absorb the random displacement. This costs $o(1)$ in TV for the joint law of the total common count and the retained information, by the supremum inside the expectation. Next replace the right half and smooth by the new left half. Its conditional distribution given the block records ignores the rare counts and satisfies the other version of \eqref{eq:shift}. This also costs $o(1)$. The use of two-edge resolution is confined to proving smoothing. The resampling itself is conditional on the coarser $k$-edge records.

Now $\widetilde F=\sum_\ell\widetilde F_\ell$ has the same conditional law as $F$ given $\mathcal H_k$ and is conditionally independent of $R$. Apply \eqref{eq:pr} and forget the subdivision. Since the result on the left below no longer depends on $k$, first sending $m\to\infty$ and then even $k\to\infty$ proves
\[
 \TV\big(\mathcal L_z(\G_m,F,R),\mathcal L_z(\G_m,F)\otimes\Pi_m\big)\to0 .
\]
The Poisson factor is the same under both laws. Combine with \eqref{eq:common}. With no rare categories use \eqref{eq:common} directly. With only the reference common category use \eqref{eq:pr} and Lemma~\ref{lem:lik}. The reference count is determined by the total and all other counts, after the negligible mergers described above.

\paragraph{Completing the minimax lower bound.}
Every sequence of kernels admits the above subsequences. A violation of uniform convergence would yield a sequence bounded away from zero, contradicting this argument. For a public probe, even one of varying law, condition first and bound by the same supremum. The records can be encoded by sorting the increments lexicographically, yielding a standard Borel space. TV between conditional laws is measurable since it is a supremum over a countable generating algebra dense under the sum of the two measures. If $m$ stays bounded, replacing the initial law and successive transitions using \eqref{eq:single} and stationarity bounds TV by $C(m+1)t$ before \eqref{eq:affine}. Restoring the whitening by \eqref{eq:affine} proves \eqref{eq:tv}. Any test meeting both error requirements needs TV at least $1-\alpha-\beta>0$. The absence of a uniform positive lower-bound constant would give a sequence with $m\eps^2\to0$ meeting them, a contradiction. This finishes Theorem~\ref{thm:main}.

\section{Recovery at logarithmic precision}\label{app:recover}

\begin{proof}[Proof of Proposition~\ref{prop:lists}]
The radius $\norm v$ is public. Normalize the direction before rounding so small radii do not make the grid expensive. The event $v=0$ has probability zero. For $m\ge3$ set
\[
 \lambda=\frac{1-r}{1+r},\qquad
 \Delta=\frac{\alpha\sqrt\lambda}{1000(1+m)^5},\qquad
 M_*=\sqrt{1000m/\alpha}.
\]
For $s_i=e^\top S_i$ outside $[-M_*,M_*]$ send an overflow symbol and reject. Otherwise send a grid point $\tilde s_i$ within $\Delta$ of $s_i$. This uses $O_{\rho,\alpha}(\log T)$ bits per edge. Write $d_i=e^\top D_i$. Use separate indices for the records in the two pools. Count matches
\[
  |\tilde s_i-\tilde s_j-d_k-d_l|\le4\Delta,
  \qquad i\ne j,\quad k<l.
\]
Sum records are ordered in this test, change records are unordered and equal values retain distinct indices. At least $m-1$ matches are guaranteed whenever no symbol overflows. Reject if there are any more.

For the analysis only, index both pools by the original time. For $i<j$,
\[
 S_i-S_j=D_i+2\sum_{i<b<j}D_b+D_j.
\]
The rows of the path incidence matrix are linearly independent. Thus the sole identities correspond to $j=i+1$ with change indices $\{i,i+1\}$. For $i>j$ the signs are reversed. Every false match requires a nonzero integer linear combination of the unrounded projected frames to lie within $8\Delta$ of zero. Under the null each such combination has Gaussian variance at least $\lambda$. Indeed the covariance of each scalar AR path dominates $\lambda I$ by the spectral density bound, and the unit projection after any rotation preserves the bound. A union bound and $\E_0 s_i^2\le4$ bound the null probability of overflow or an extra match by
\[
 \frac{16m^4\Delta}{\sqrt{2\pi\lambda}}+\frac{4m}{M_*^2}<\alpha/4.
\]

On every remaining path the true matches exhaust the list. They give a directed path through the sum records. Each two successive matches share exactly the intervening change record. This identifies the interior records, then the remaining change in each end match identifies the two end records. The argument is deterministic and applies to every alternative. Use the paired test at level $\alpha/2$, replacing $A_i$ by $f_a(\norm v\,\tilde s_i)$ and increasing the threshold by $2\Delta$. For the exact projection the deterministic score is the conditional mean of the original bit, so its target is identical and the second-moment bounds still apply. The coordinate Lipschitz constant of $f_a$ is at most one, hence the absolute change in $\net Q$ is at most $2\Delta$. Both error bounds follow by comparison to the unrounded statistic with true matches on the original path, without conditioning its distribution on recovery. For $m<3$ always accept.

Sort the $\binom m2$ change sums with their index pairs. For each ordered difference of sum records, find both endpoints of its closed tolerance interval by binary search. Count the resulting range before enumerating it, rejecting as soon as the running count reaches $m$. At most $m-1$ matches need to be expanded. This gives the stated time and storage costs.
\end{proof}

\section{Upper bounds in any fixed dimension}\label{app:dim}
Replace 2 by fixed $d$ in the model and losses. Let the coordinates be independent with $1>r=\rho_1\ge\cdots\ge\rho_d=q_*>0$ and sample the projection vectors uniformly in the $d$-dimensional unit ball. No distinctness or gap between successive correlations is required.

\begin{proposition}\label{prop:dim}
For each such spectrum, $\cA$ admits a spectrum-free $O(\eps^{-1})$ rule. With known spectrum, $\cB$ admits an $O(\eps^{-2})$ rule under whitening and an $O(\eps^{-1})$ rule for Gaussian marginals. Constants can depend on the dimension and the spectrum.
\end{proposition}
\begin{proof}
The arguments for \eqref{eq:loss}, Lemma~\ref{lem:far}, \eqref{eq:quad} and \eqref{eq:slots} apply verbatim with $q_*$ in place of $s$ as the minimum correlation. In particular \eqref{eq:slots} uses only three occupied slots counted with multiplicity. The paired threshold is unchanged. For the count, replace 7 in \eqref{eq:thresholds} by $1+\sqrt{G_d}$ where $G_d=4d(d+2)\ge\E_0\norm D^4$. The proof of \eqref{eq:plug} still applies.

\paragraph{Gaussian marginal.}
For each $\gamma$ from the slot argument let $P=\prod_i\rho_i^{\gamma_i}$. Its contribution to $\QQ(u)$ divided by $\gamma!$ is
\begin{equation}
 \sum_{i:\gamma_i>0}(\rho_i^2-P)\,g_i^2/\gamma_i.
 \label{eq:group}
\end{equation}
The marginal Gaussian identity and a first-order miss of the sum fit give $\sum_i g_i=0$ and $\sum_i g_i/(1+\rho_i)=0$. With $b(x)=(1-x)/(1+x)$ these imply $\sum_i b(\rho_i)g_i=0$. We show that \eqref{eq:group} is positive on every nonzero vector in this last hyperplane.

At most one occupied coordinate can have $\rho_i^2\le P$, since the product of two occupied correlations is strictly larger than $P$ when $|\gamma|\ge3$. If all coefficients are nonnegative, the constraint excludes support on a single zero. Otherwise the unique negative coordinate $k$ has $\gamma_k=1$. Put $q=\rho_k$ and $p=P/q>q$. All other occupied $\rho_i$ are at least $p$. For $a,c\in(0,1)$,
\[
 b(ac)\ge c\,b(a)+a\,b(c).
\]
In fact divide $1-ac=(1-a)+a(1-c)$ by $1+ac$ and compare the two terms separately. Iterating with multiplicity gives
\[
 p^2\sum_{i\ne k}\gamma_i b(\rho_i)^2/\rho_i^2
 \le\left(\sum_{i\ne k}\gamma_i(p/\rho_i)b(\rho_i)\right)^2
 \le b(p)^2<b(q)^2 .
\]
For $A_*=\sum_{i\ne k,\ \gamma_i>0}\rho_i^2 g_i^2/\gamma_i$, the constraint and Cauchy--Schwarz yield
$g_k^2\le A_* b(p)^2/(p^2 b(q)^2)$. The magnitude of the negative term is at most
$(q/p)(1-q/p)b(p)^2 A_*/b(q)^2$. The positive terms contribute at least $(1-q/p)A_*$. Since $A_*>0$ for a nonzero constrained vector, the assertion follows. Summing contradicts \eqref{eq:quad}.

\paragraph{General whitening.}
With $\zeta=\alpha/3$ use the two fits and replace the third test in \eqref{eq:thresholds} by
\[
 \widehat K=I-\frac1{2m}\sum_{i<m}D_iD_i^\top\min(1,\sqrt m/\norm{D_i}^2),\qquad
 \max_j\{\lambda_j(\widehat K)-\rho_j\}>
 \frac{G_d+\sqrt{V_\rho G_d/\zeta}}{2\sqrt m},
\]
using descending eigenvalues and zero matrix for a zero increment. The null truncation bias in Frobenius norm is at most $G_d/(2\sqrt m)$. The squared centered Frobenius norm has expectation at most $V_\rho G_d/(4m)$ by \eqref{eq:row}. Weyl's inequality gives size. Also $\E\widehat K\succeq K$, and the local fluctuation has expected squared norm $O((1+\sqrt m\,t^2)/m)$ by the truncation argument in Appendix~\ref{app:tests}.

If $m\eps^2\to\infty$ and misses persist, the far case is excluded. Locally every $\lambda_i(K)\le\rho_i+o(t^2)$. Since $K\succeq0$ and $\tr K^2\ge\sum_i\rho_i^2$, equality up to $o(t^2)$ holds for each eigenvalue. Expand $\tr K^l$ using \eqref{eq:W} for $1\le l\le\#\{\rho_i\}$. Thus $\sum_i\rho_i^{l-1}W_{t,ii}=o(1)$. Inverting the Vandermonde matrix on distinct values gives $\sum_{i\in G}W_{t,ii}=o(1)$ on each group $G$ of equal correlations. Weak lower semicontinuity and compactness give
\[
 \sum_{i\in G}\bkt{u_i}{(\rho_i I-\TT)u_i}\le0.
\]
Choose the largest correlation group containing a nonzero component of $u$. For any nonzero $u_{i,\mu}$ in it the sum constraint requires a second occupied component $j\ne i$ with nonzero coefficient in $\gamma=\mu+e_i$. Thus $\rho_j\le\rho_i$ and $\mu_j\ge1$. Since $|\mu|\ge2$, $\rho^\mu\le r\rho_i<\rho_i$. The displayed sum is strictly positive, a contradiction.
\end{proof}

A two-coordinate alternative with the identity on all other axes transfers the complete-path linear lower bound whenever a suitable pair exists, including in the Gaussian class under the strict inequality of Theorem~\ref{thm:strict}. This transfer does not establish a quadratic histogram lower bound. Extra coordinates can help align the records. In the reversal estimate, an anchor radius $\eta$ would give terms $n^{-1/2}\eta^{-d/2}$ and $n^{3/2}\eta^2$. Making both $o(n^{1/4})$ by these estimates alone would require $\eta\gg n^{-3/(2d)}$ and $\eta\ll n^{-5/8}$, which are incompatible for $d\ge3$.

\section{Synthetic evaluation}\label{app:exp}

\subsection{Two fixed encoders}
Set $r=.99$, $s=.8$, $c=c_+=180/199$, and $t\in\{1/64,1/32,1/16\}$. The null draws a Haar orthogonal matrix independently for each path. Each alternative below uses a fixed map. No receiver observes the latent path, encoder, true axes, values of $L$ or $\delta$, or the parameters of the random scramble.

\paragraph{W, a whitened polynomial.}
Rotate the vector
\[
 \left(\frac{x+txy}{\sqrt{1+t^2}},\frac{y-ct\He_2(x)}{\sqrt{1+2c^2t^2}}\right)
\]
by the angle $\theta\in[0,\pi/4]$ defined by
\[
 k_1=\frac{r+t^2rs}{1+t^2},\qquad
 k_2=\frac{s+2c^2t^2 r^2}{1+2c^2t^2},\qquad
 \sin^2(2\theta)=\frac{2(k_1^2+k_2^2-r^2-s^2)}{(k_1-k_2)^2}.
\]
All three right sides for $\sin^2(2\theta)$ lie strictly between zero and one by rational substitution. Hermite orthogonality gives whitening, pre-rotation lag matrix $\diag(k_1,k_2)$, and $\delta=2-(1+t^2)^{-1}-(1+2c^2t^2)^{-1}$. Rotating reduces the squared diagonal sum by $(k_1-k_2)^2\sin^2(2\theta)/2$, yielding $L=L_0$. The unrotated first coordinate is a Gaussian scale mixture with fourth moment greater than three. The rotation preserves non-Gaussianity of the joint vector.

\paragraph{G, a Gaussian-preserving flow.}
Take the time-$t$ flow $\Phi_t$ of $V=(xy,1-x^2)$. Along a trajectory the derivative of squared radius is $2y$, so the radius grows at speed at most one in either time direction. The flow is global and $\divg(\varphi V)=0$ implies exact Gaussian preservation. Parity in $x$ makes $M$ and $K$ diagonal. With $\mathcal D=V^\top\nabla$ and $f$ equal to either coordinate function, the integral remainder and measure preservation give
\begin{equation}
 \left\|f\circ\Phi_t-\sum_{j<n}t^j\mathcal D^j f/j!\right\|_2
 \le e_f=|t|^n\norm{\mathcal D^n f}_2/n!.
 \label{eq:flowerr}
\end{equation}
A linear coefficient has error at most $e_f$ and a lag inner product has error at most $e_f(2+e_f)$. The accompanying code uses rational Hermite coefficients and upward rounding for square roots at $n=24$ to certify $\delta\ge2t^2$ and $L<L_0$. In increasing amplitude order, W has $\delta$ approximately $.0006434,.0025710,.0102423$, and G has $.0007322,.0029268,.0116731$. Thus the two arms share amplitude, with distinct errors.

The simulation uses double precision and the degree-23 time expansion for G. Sharing the uniform coins, the union bound for changing any bit by the expansion alone is $2m(e_x+e_y)<6.03\cdot10^{-14}$ at the longest length. This uses the Lipschitz property of the success probability. It excludes floating-point error and gives no TV guarantee for observers of exact changes. Development checks included direct integration, inverse flow, a higher-order expansion, score derivatives, and wrong-sign controls.

\subsection{Statistics for the same paths}
Table~\ref{tab:all} uses the method names in the accompanying code. The directional scores use the same $c$ in both arms. For methods requiring axes, sort eigenvectors of $\overline{DD^\top}$ by increasing eigenvalue and express observations and probe coordinates in that basis. All final scores are invariant to independent sign choices of the eigenvectors. The use of single-edge variances to scale features below makes no assertion that the edges are independent.

\paragraph{Ordered path.}
For output coordinate columns $u,v'$ in the estimated basis let $P_\rho$ be the inverse of the scalar stationary AR covariance on all $m+1$ vertices. FullScore is
\[
 \left|\sum_{i=0}^m
    \{u_i v'_i(P_r u)_i-c(u_i^2-1)(P_s v')_i-v'_i\}\right|.
\]
At fixed axes this is the absolute Gaussian pushforward score in the direction $(xy,-c\He_2(x))$. FullSkew and FrameSkew are Mardia skewness \citep{mardia}, the squared Frobenius norm of the empirical third moment tensor after centering and whitening all adjacent pairs or all single frames, respectively. The single-frame statistic still uses a dependent sample.

\paragraph{Changes only.}
Write $a_0=(1+r)/2$, $b=(1-r)/2$, $q=(1+s)/2$, $d=(1-s)/2$, $h=\sqrt{a_0 d/b}$, $k=-2c\sqrt{a_0 b/d}$. Standardize the two change coordinates by dividing by $2\sqrt b,2\sqrt d$ to get $X,Y$. Let
\[
 W_D=(q+h^2-1,k^2-2c^2,q,(h+k)^2),\qquad
 F_D=(\He_2(X),\He_2(Y),\He_4(X),\He_2(X)\He_2(Y)).
\]
Dscore is $Z_D=\sqrt m\,W_D^\top\overline{F_D}/\sqrt{\sum_j W_{D,j}^2 v_j^*}$ with $v^*=(2,2,24,4)$. To see the choice, represent the two null frames as $(\sqrt{a_0}U\pm\sqrt b X,\sqrt q V\pm\sqrt d Y)$ with four independent standard normals. Before the rotation in W the standardized changes become
\[
 \left(\frac{X+t(\sqrt q VX+hUY)}{\sqrt{1+t^2}},
       \frac{Y+tkUX}{\sqrt{1+2c^2t^2}}\right).
\]
The linear perturbation is conditionally centered given $X,Y$. For a smooth test function the second derivative of its expectation at zero has drift $(-X,-2c^2Y)$ and second derivative coefficients $qX^2+h^2Y^2,hkXY,k^2X^2$ in the two diagonal and shared off-diagonal positions. Gaussian integration by parts gives $W_D^\top F_D$. Deig uses the smallest eigenvalue of $\overline{DD^\top}$, Dtrace uses $\widehat H$ from \eqref{eq:thresholds}, Dkurt uses the absolute difference of Mardia kurtosis from eight, and DR uses $|\widehat R|$.

\paragraph{Count.}
B3 is the maximum of the three left sides of \eqref{eq:thresholds} divided by their respective cutoffs. For Bcount use $|Z_N|=|\bar A-p|/\sigma_N$. In estimated coordinates let
\[
 g=1+2\sum_j(1+\rho_j)v_j^2,\quad p=G(g-1,a),\quad
 \gamma_l=\sum_j v_j^2(1+\rho_j)^2\rho_j^{l-1}.
\]
Here $v$ denotes the sum probe. With fixed null axes, $\gamma_l$ is the covariance of projected sums at lag $l\ge1$. Gaussian integration then gives
\[
 m\sigma_N^2=p(1-p)+2\sum_{l=1}^{m-1}(1-l/m)
 \left\{(g^2-\gamma_l^2)^{-1/2}\exp[-a^2/(g+\gamma_l)]-p^2\right\}.
\]
The implementation omits terms with $r^{l-1}<10^{-12}$. Bmix is $\sqrt{(Z_D)_+^2+Z_N^2/4}$. The count receiver gets an integer, the scrambled changes and public probes.

\paragraph{Paired bit.}
A4 uses $\max(|\net Q|,|\net R|)$. For the directional comparison set
\[
 l_1=2(q-cb)v_2,\qquad l_2=2(\sqrt{bd}+\sqrt{a_0}(h+k))v_1,\qquad
 F=l_1\He_2(X)+l_2XY,\qquad
 Z_P=\frac{\sqrt m(\overline{AF}-\bar A\bar F)}{\sqrt{p(1-p)(2l_1^2+l_2^2)}} .
\]
In the unrotated W direction, differentiating the expectations of the bit times $(\He_2(X),XY,\He_2(Y))$ at zero in fixed axes gives $\E[f'_a(v^\top S)](2l_1,l_2,0)$. This follows by substituting the four independent normals above and integrating by parts in $U,V$. The three features have variances $(2,1,2)$ under the single-edge null. Apaired takes $|Z_P|$. Amix takes $\sqrt{\mathrm{Bmix}^2+Z_P^2}$ and Wrong uses the same formula after an additional independent permutation of the bits. The true and false pairings have the same count.

\subsection{Calibration and paired comparison}
Random streams use PCG64DXSM, indexed by split, block of paths and source of randomness. The private protocol and code were frozen in stages before calibration and testing. The supplement includes an English rendering of the design and a replay with the original random streams. Development used 32 paths. A finite-difference check initially exceeded tolerance and was verified by step refinement and extrapolation before calibration. We did not change the score or tolerance. At each length each method uses the 7,600th smallest of 7,999 independent null scores. Break ties by independent uniforms and reject strictly above the resulting joint threshold. Under exchangeability the marginal size averaged over calibration is $400/8000$ per comparison. Rotation invariance of the scores with the probes transformed jointly, and spherical probe laws, give the same null law for every fixed rotation. Realized size conditional on the calibration data varies. We do not combine methods into an omnibus decision.

The 3,200 independent test paths each supply both lengths, all arms, probes, private uniforms and matched sources of permutation randomness. The primary setting was W at $1/64$ and $m=8192$. We required Amix to exceed Bmix, Dscore and Wrong each by at least five percentage points, with all three interval lower endpoints positive and all four empirical null rates between $3.5\%$ and $6.5\%$. Resample calibration and test paths independently with replacement 2,000 times, preserving each path's linked observations. Reselect each threshold on the resampled calibration data. The three primary percentile intervals have nominal coverage $98\frac13\%$ each for approximate Bonferroni control. Other intervals are descriptive at $95\%$. The supplementary tables also give Wilson intervals conditional on calibration.

The respective counts of paths rejected only by Amix versus only by its comparator were $(572,122)$, $(573,116)$ and $(628,103)$. Differences in percentage points were $14.06$ $[11.81,16.25]$, $14.28$ $[11.90,16.42]$ and $16.41$ $[13.88,18.66]$. The three comparisons met the criterion. A4 minus B3 was $-0.88$ $[-2.41,0.41]$, and Amix trailed FullScore by $74.47$ $[72.78,76.47]$. The weakest Amix power was $10.31\%$ in G at $1/64$ and $m=2048$. At $1/16$ and $m=8192$ it missed one G path detected by Bmix. Zero-width bootstrap intervals at saturation cannot establish equivalence.
\begin{table}[htbp]\centering
\caption{Rejection percentages for every calibrated method and setting. The number following W or G is $1/t$, and $m$ is the number of changes. Each entry uses 3,200 test paths. Both panels use the same split. Rounded values of 100\% need not imply perfect population power.}\label{tab:all}
\small\setlength{\tabcolsep}{4.1pt}
\begin{tabular}{@{}lrrrrrrrr@{}}\toprule
Arm & $m$ & A4 & B3 & Amix & Bmix & Dscore & Wrong & FullScore\\\midrule
H0 & 2048 & 5.09 & 5.22 & 5.25 & 5.06 & 4.91 & 4.97 & 5.25\\
 & 8192 & 4.31 & 5.00 & 4.84 & 4.53 & 4.38 & 5.97 & 4.50\\
\midrule
W64 & 2048 & 4.56 & 5.69 & 10.78 & 7.91 & 7.97 & 6.81 & 76.66\\
 & 8192 & 4.53 & 5.41 & 25.53 & 11.47 & 11.25 & 9.13 & 100.00\\
W32 & 2048 & 4.88 & 5.59 & 33.44 & 23.66 & 24.13 & 17.56 & 99.63\\
 & 8192 & 4.72 & 5.44 & 70.75 & 55.72 & 55.81 & 43.63 & 100.00\\
W16 & 2048 & 5.19 & 5.72 & 89.16 & 86.47 & 86.81 & 79.47 & 100.00\\
 & 8192 & 6.00 & 5.50 & 100.00 & 100.00 & 100.00 & 99.97 & 100.00\\
\midrule
G64 & 2048 & 4.88 & 5.81 & 10.31 & 7.81 & 7.91 & 6.81 & 75.88\\
 & 8192 & 4.22 & 5.41 & 24.97 & 11.38 & 11.16 & 9.25 & 100.00\\
G32 & 2048 & 4.81 & 5.88 & 32.84 & 23.38 & 24.09 & 16.78 & 99.59\\
 & 8192 & 4.59 & 5.28 & 70.63 & 54.97 & 54.97 & 42.69 & 100.00\\
G16 & 2048 & 4.84 & 5.72 & 89.22 & 86.38 & 87.16 & 79.22 & 100.00\\
 & 8192 & 5.56 & 5.31 & 99.97 & 100.00 & 100.00 & 99.97 & 100.00\\
\bottomrule\end{tabular}\par
\medskip
\begin{tabular}{@{}lrrrrrrrrr@{}}\toprule
Arm & $m$ & Apaired & Bcount & Deig & Dtrace & Dkurt & DR & FullSkew & FrameSkew\\\midrule
H0 & 2048 & 4.41 & 5.00 & 5.72 & 5.22 & 4.72 & 3.78 & 4.59 & 4.34\\
 & 8192 & 4.75 & 5.22 & 5.16 & 5.28 & 5.03 & 4.13 & 4.88 & 5.00\\
\midrule
W64 & 2048 & 10.78 & 4.97 & 7.41 & 5.28 & 5.28 & 4.28 & 5.28 & 4.34\\
 & 8192 & 25.13 & 4.75 & 9.69 & 5.34 & 5.84 & 5.06 & 6.84 & 5.00\\
W32 & 2048 & 25.50 & 4.81 & 15.97 & 5.41 & 7.63 & 4.22 & 7.44 & 4.50\\
 & 8192 & 51.53 & 4.78 & 34.41 & 5.69 & 14.19 & 5.13 & 24.53 & 5.00\\
W16 & 2048 & 51.22 & 5.09 & 67.56 & 5.94 & 34.16 & 4.31 & 44.72 & 4.75\\
 & 8192 & 73.34 & 4.81 & 99.09 & 6.81 & 85.09 & 5.41 & 100.00 & 5.38\\
\midrule
G64 & 2048 & 10.78 & 5.00 & 7.38 & 5.22 & 5.28 & 4.22 & 5.28 & 4.34\\
 & 8192 & 25.03 & 4.81 & 9.72 & 5.47 & 5.81 & 5.06 & 6.75 & 4.97\\
G32 & 2048 & 25.06 & 5.09 & 16.06 & 5.47 & 7.41 & 4.19 & 7.25 & 4.34\\
 & 8192 & 51.69 & 4.75 & 34.28 & 5.88 & 13.91 & 5.13 & 23.16 & 4.88\\
G16 & 2048 & 51.91 & 5.22 & 68.44 & 6.56 & 32.84 & 4.16 & 42.06 & 4.38\\
 & 8192 & 74.25 & 4.94 & 99.22 & 7.47 & 83.00 & 5.25 & 100.00 & 4.97\\
\bottomrule\end{tabular}\par
\end{table}

\subsection{A post hoc upper bound on power at the literal thresholds}\label{app:cap}
This calculation concerns only the level thresholds in Section~\ref{sec:upper} and \eqref{eq:thresholds}, with $\alpha=.05$. It applies to the exact W and G maps at the specified amplitudes, independently of the Monte Carlo draws. It places no bound on the same scores after calibration.

Write $d_i=w^\top D_i$, $q_D=\overline{\norm D^2}$, $b_D=\norm{Y_0-Y_m}/m$, $F(x)=x\exp(-z^2x^2/2)$, $h_i=e^{-d_i^2/2}$. For any bits and probes,
\begin{align}
 |\net Q|&\le \tfrac12 e^{-1/2}\sqrt{q_D},\notag\\
 |\net R|&=|\bar C-F(\bar h)|\le e^{-1/2}b_D+q_D/\sqrt8+3q_D^2/16.
 \label{eq:cap}
\end{align}
For the first inequality, empirical Cauchy--Schwarz gives the product of two standard deviations. The first is at most $1/2$. Bound the second by the root mean square distance from $e^{-z^2/2}$ using the $e^{-1/2}$ Lipschitz constant.

For the second, take $N$ standard normal and $c_0=F'(1)=(1-z^2)e^{-z^2/2}=\E[N^2e^{-\ii zN}]$. For any real $d$,
\[
 e^{-(d-z)^2/2}-F(1)-ze^{-z^2/2}d-c_0(e^{-d^2/2}-1)
 =\operatorname{Re}\E[(e^{-\ii zN}-c_0)(e^{\ii dN}-1-\ii dN)].
\]
Adding $(dN)^2/4$ to the second factor leaves the expectation unchanged. Since $|\sin y-y\cos y|\le y^2/2$ by integration,
\[
 \left|\frac{e^{\ii u}-1-\ii u}{u^2}+\frac14\right|^2
 =\frac1{16}+\frac{[2\sin(u/2)-u\cos(u/2)]^2}{u^4}\le\frac18 .
\]
Under the probability weighted by $N^2$, the first factor has second moment $1-c_0^2\le1$, giving a bound $d^2/\sqrt8$. The average linear term uses $\bar d=w^\top(Y_0-Y_m)/m$. Also $1-\bar h\le q_D/2$ and $\sup_{[0,1]}|F''|\le3/2$. For the latter, at $u=|z|x\le1$ use $u(3-u^2)/(1+u^2/2)\le3/2$. After clearing the denominator, $2u^3+1.5u^2-6u+3=3/16-3v/8+v^2(6+2v)>0$ for $v=u-3/4\in[-3/4,1/4]$. Taylor's theorem now gives \eqref{eq:cap}.

Use $(q_*,b_*)=(.80,.04)$ for $m=2048$ and $(.52,.01)$ for $m=8192$. On $q_D\le q_*$ and $b_D\le b_*$, the right sides for $|\net R|$ are at most $.42748$ and $.24085$, respectively, both below $\sqrt{480/m}$, as are the covariance bounds. The count threshold for $|\net R|$ is larger. Its other two thresholds exceed the respective maxima $1$ and $2-r-s=.21$. Hence any rejection requires $q_D>q_*$ or $b_D>b_*$.

Take $P$ to be W before rotation or the time polynomial from \eqref{eq:flowerr} with $n=12$ for G. Use $e=0$ for W and $e=e_x^2+e_y^2$ at $n=12$ for G. Put $F_i^P=\norm{P(Z_i)-P(Z_{i+1})}^2$, $\mu=\E F_i^P$ and $H(x)=\E[F_i^P\mid Z_i=x]-\mu$. For W, undo the rotation before comparing increments. This preserves $q_D$. In these common coordinates the expected mean squared increment error is at most $4e$. Since $\sqrt{q_*-.002}+.001\le\sqrt{q_*}$, Markov's inequality bounds the error in replacing $q_D$ by $\overline{F^P}$ at the reduced threshold by $4\cdot10^6e$. Reversibility and symmetry of the edge function give $\cov(F_i^P,F_{i+j}^P)=\bkt H{\TT^{j-1}H}$ for $j\ge1$. All terms are nonnegative. Positivity of $\TT^m$ gives $\E\norm{Y_0-Y_m}^2\le4$. Thus, with the inverse taken on mean-zero polynomials,
\[
 V_P=\var(F_i^P)+2\bkt H{(I-\TT)^{-1}H},\qquad
 \PP(\text{either rule rejects})\le
 \frac{V_P}{m(q_*-.002-\mu)^2}+4\cdot10^6e+\frac4{m^2 b_*^2}.
\]
Here $q_*-.002>\mu$ throughout. The supplement computes the expression by rational Hermite expansion and independently by a polynomial solution to the Poisson equation. The largest upper bounds over all six alternatives are $0.1753\%$ and $0.4895\%$ for the shorter and longer paths. These upper bounds do not determine the ordering of the true powers.

\end{document}